\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{mathrsfs}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Pfaffian boundary correlations in the critical planar phi4 model with deep wells},pdfauthor={Yan Ru Pei},pdfkeywords={phi4 lattice model, Ising universality, boundary correlations, Pfaffian, renormalization group, Grassmann integral, random cluster model}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cQ}{\mathcal Q}

\newcommand{\cV}{\mathcal V}
\newcommand{\cT}{\mathcal T}
\newcommand{\cX}{\mathcal X}
\newcommand{\Hop}{\mathsf H}
\newcommand{\Top}{\mathsf T}
\newcommand{\Kop}{\mathsf K}
\newcommand{\eps}{\epsilon}
\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\arctanh}{arctanh}
\DeclareMathOperator{\arcsinh}{arcsinh}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\title{\bfseries Pfaffian boundary correlations in the critical\\ planar \(\phi^4\) model with deep wells}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25557350}{doi:10.5281/zenodo.25557350}}
\begin{document}
\maketitle
\begin{abstract}
We consider real spins on the square lattice with nearest-neighbour ferromagnetic coupling and single-site weight \(\exp(-\kappa(\phi^2-1)^2)\). At the critical inverse temperature \(\beta_c(\kappa)\) of the plane, and in the half-plane with free boundary conditions, we prove that the correlations of spins on the boundary row satisfy the Pfaffian relations asymptotically. For every \(0<\theta<1\) and every \(\kappa\ge\kappa_0(\theta)\), the correlation of \(m\) boundary spins with minimal spacing \(d\) equals \(Z_\sigma^m\) times the Pfaffian of the boundary two-point function of a critical nearest-neighbour Ising model, with an error of at most \(m!\,C_\theta^m\kappa^{-1}d^{-m/2-\theta}\). The Ising model has slightly different couplings along the wall and across it, and these couplings, \(Z_\sigma\) and \(\beta_c(\kappa)\) are within \(O_\theta(\kappa^{-1})\) of their values at infinite depth. For deep wells this answers a question of Gunaratnam, Panagiotis, Panis and Severo. The amplitudes \(|\phi_x|\) are integrated out by an exact change of Grassmann variables which leaves the boundary insertions unchanged. The resulting interaction has unbounded range and degree. We control it by a renormalization group iteration that is uniform on cylinders of height \(M\) and arbitrary circumference \(L\ge M\). This uniformity identifies the state obtained with the one defined through free rectangles.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the result}

Let \(\Lambda\) be a finite subgraph of the square lattice. We consider the probability measure on \(\phi\in\R^\Lambda\) proportional to
\begin{equation}\label{eq:model}
 \exp\Big(\beta\sum_{xy\in E(\Lambda)}\phi_x\phi_y-\kappa\sum_{x\in\Lambda}(\phi_x^2-1)^2\Big)\prod_{x\in\Lambda}\dd\phi_x ,\qquad \kappa>0,\ \beta\ge0,
\end{equation}
and write \(\ang{\cdot}_\Lambda\) for its expectation. As \(\kappa\to\infty\) the spins concentrate on \(\pm1\) and the model becomes the nearest-neighbour Ising model. At every finite depth \(\kappa\) the amplitudes \(|\phi_x|\) fluctuate.

Let \(m^*(\beta)\) be the magnetization of the plus state on \(\Z^2\) \cite{LP,GPPS22} and
\[
 \beta_c(\kappa)=\inf\{\beta\ge0:\ m^*(\beta)>0\}.
\]
On the half-plane \(\HH=\Z\times\{1,2,\dots\}\) we use the free state, the limit of \(\ang{\cdot}_\Lambda\) along rectangles \(\Lambda\uparrow\HH\). By Griffiths' inequalities the correlations increase with \(\Lambda\), so any other exhaustion by finite subgraphs gives the same limit. For a set \(A=\{y_1,\dots,y_m\}\) of distinct sites \(y_i=(x_i,1)\) of the wall, listed from right to left so that \(x_1>\dots>x_m\), put
\[
 G(A)=\Big\langle\prod_{i=1}^m\phi_{y_i}\Big\rangle_{\HH},\qquad G_{ij}=G(\{y_i,y_j\}),\qquad d=\min_{i\ne j}|x_i-x_j| .
\]

The comparison is with the Ising model on \(\HH\) whose horizontal and vertical couplings have hyperbolic tangents \(z\) and \(t=(1-z)/(1+z)\). This relation is the condition for criticality. We write \(I_z(n)\) for its two-point function on the wall at distance \(n\), with free boundary conditions. It is given by the integral \eqref{eq:Fk} below and satisfies
\begin{equation}\label{eq:Iasym}
 I_z(n)=\frac1{\pi t\,n}+O(n^{-2}),\qquad I_z(n)>0 .
\end{equation}
At the isotropic point \(z_I=\sqrt2-1\), \(\beta_I=\arctanh z_I\), this is the classical constant \((1+\sqrt2)/\pi\) \cite{MW}.

\Needspace{12\baselineskip}
\begin{theorem}\label{th:main}
For every \(0<\theta<1\) there are finite \(\kappa_0(\theta)\) and \(C_\theta\) such that the following holds for each \(\kappa\ge\kappa_0(\theta)\). The critical point satisfies \(|\beta_c(\kappa)-\beta_I|\le C_\theta\kappa^{-1}\). There are real numbers \(z\) and \(Z_\sigma\) with \(|z-z_I|+|Z_\sigma-1|\le C_\theta\kappa^{-1}\) such that at \(\beta=\beta_c(\kappa)\), for all even \(m\ge2\) and all \(A\) as above,
\begin{equation}\label{eq:main}
 \Big|G(A)-Z_\sigma^m\Pf\big[I_z(|x_i-x_j|)\big]_{i<j}\Big|\le m!\,C_\theta^m\,\kappa^{-1}d^{-m/2-\theta}.
\end{equation}
The same moments are obtained on cylinders of height \(M\to\infty\), periodic in the horizontal direction with arbitrary even circumference \(L\ge M\).
\end{theorem}

Here \(\Pf[a_{ij}]_{i<j}\) is the Pfaffian of the antisymmetric matrix with entries \(a_{ij}\) above the diagonal, so for \(m=4\) it is \(a_{12}a_{34}-a_{13}a_{24}+a_{14}a_{23}\).

\begin{corollary}\label{co:four}
Let \(\theta,\kappa,z,Z_\sigma\) be as in Theorem~\ref{th:main} and \(t=(1-z)/(1+z)\). Fix \(s_1>s_2>s_3>s_4\) and put \(x_i=\lfloor s_iR\rfloor\). As \(R\to\infty\),
\[
 G_{ij}=\frac{Z_\sigma^2}{\pi t\,|s_i-s_j|R}+O_{s,\theta}(R^{-1-\theta}),
\]
and for all \(R\ge R_0(s,\theta)\),
\[
 \frac{\big|G(\{y_1,y_2,y_3,y_4\})-G_{12}G_{34}+G_{13}G_{24}-G_{14}G_{23}\big|}{G_{13}G_{24}}\le C_{s,\theta}\,\kappa^{-1}R^{-\theta}.
\]
\end{corollary}

The depth \(\kappa\) is fixed while the spacing tends to infinity. We do not assume, and do not prove, that the magnetization vanishes at \(\beta_c(\kappa)\). We also claim neither that \(z\) and \(Z_\sigma\) are unique nor that they depend smoothly on \(\kappa\). They are chosen for a given \(\theta\).

\subsection{The question of Gunaratnam, Panagiotis, Panis and Severo}\label{sec:problem}

The second open problem in \cite{GPPS22} asks for a proof that the boundary spin correlations of the nearest-neighbour \(\phi^4\) model on \(\Z^2\) satisfy the Pfaffian relations asymptotically at criticality. It is restated as a conjecture in \cite[Section~2.1]{EHL}. In \cite{GPPS22} the single-site weight is \(\exp(-g\phi^4-a\phi^2)\) with \(g>0\) and \(a\in\R\). If \(a<0\), the substitution \(\phi=s\psi\) with \(s^2=-a/(2g)\) turns this weight, up to a constant, into \(\exp(-\kappa(\psi^2-1)^2)\) with \(\kappa=a^2/(4g)\), and turns \(\beta\) into \(\beta s^2\). So Theorem~\ref{th:main} answers the question for all \((g,a)\) with
\[
 a<0,\qquad a^2\ge4\kappa_0(\theta)\,g ,
\]
for spins on the wall row of the free half-plane, and it gives a rate. No value of \(\kappa_0(\theta)\) is computed. The theorem does not cover shallow double wells, single wells (\(a\ge0\)), other domains or other boundary conditions. The first open problem of \cite{GPPS22}, continuity of the transition in two dimensions, is not addressed.

For the Ising model the boundary correlations of any planar graph are exactly Pfaffian \cite{GBK}. For \(\phi^4\) at \(\beta>0\) on a connected finite graph with at least four marked sites this cannot hold exactly, by \cite[Lemma~10]{EHL}. Van Engelenburg, Heeney and Lis \cite{EHL} also show that a spin model on a finite graph whose boundary correlations satisfy the Pfaffian relations exactly has the correlations of a planar Ising model.

\subsection{Related work}

Aizenman, Duminil-Copin, Tassion and Warzel \cite{ADTW} proved asymptotic Pfaffian relations at the critical point for two-dimensional Ising models with finite-range pair interactions, by random currents. Cava, Giuliani and Greenblatt \cite{CGG} proved a quantitative statement for weak even finite-range perturbations of the nearest-neighbour Ising model, on the half-plane obtained from cylinders of bounded aspect ratio. The form of \eqref{eq:main}, including the factor \(m!\) and the power of \(d\), is theirs. Their work rests on the analysis of the cylinder by Antinucci, Giuliani and Greenblatt \cite{AGG22,AGG23}. From these papers we take the Grassmann form of the boundary insertion, the closure of the critical fields by one fictitious row at each wall, and the separate scaling dimensions of bulk and edge terms.

Three points are different here. First, the spins are unbounded, and the amplitude \(|\phi_y|\) multiplies the spin at each observation site. Conditionally on the amplitudes the signs form an Ising model, but with random couplings and with a weight that contains its partition function. Second, the interaction left after integrating the amplitudes has unbounded range and unbounded degree. Third, the free state on \(\HH\) is reached from cylinders by sending the circumference to infinity before the height, so the estimates must be uniform in the aspect ratio. In \cite{AGG23} the removal of the restriction to bounded aspect ratio is mentioned as an expected extension.

The renormalization group arguments below are written for real parameters and are self-contained, apart from standard identities. They differ from the tree expansions of \cite{AGG22,AGG23,CGG}. We iterate a one-scale map in a norm that sums over all degrees, and we do not extract local parts from the terms that contain marked spins.

\subsection{What is taken from the literature}\label{sec:inputs}

The proof uses the following external results.
\begin{enumerate}
\item The Grassmann representation of boundary correlations of the nearest-neighbour Ising model, \cite{MW,CGG}, stated in Lemma~\ref{le:kast}.
\item The Koteck\'y--Preiss convergence criterion \cite{KP} and the Battle--Brydges--Federbush formula for truncated Grassmann expectations \cite{BF,GMR}.
\item For the \(\phi^4\) model: Griffiths' and Ginibre's inequalities, the plus state, and the equality of the thresholds for magnetization and susceptibility \cite{SG,Gin,LP,ABF,GPPS22}.
\item One estimate for the supercritical phase, a surface-order bound for the free random cluster measure, from Gunaratnam, Panagiotis, Panis and Severo \cite[Lemma~5.9]{GPPS25}. It is stated as Theorem~\ref{th:GPPS}.
\end{enumerate}
Items 1 to 3 are published. Reference \cite{GPPS25} is a preprint. Its proof of Lemma~5.9 needs a small number of corrections, one of them in a lemma of \cite{GPPS22} that it uses. We state them with proofs in Appendix~\ref{app:corr}. None of them changes a statement used here. A second treatment of the supercritical phase, for more general spins, is in the preprint \cite{GKPPS}.

The bounds on the free critical propagator that we need are known above the last scale. They are Proposition~2.3 of \cite{AGG22}. Section~\ref{sec:cov} gives a different and short proof that covers all scales, including the last one on cylinders with \(L\gg M\), so the argument does not depend on that proposition.

\subsection{Outline}

\emph{Integration of the amplitudes} (Section~\ref{sec:grass}). For fixed amplitudes \(a_x=|\phi_x|\) the wall correlations of the signs are Grassmann integrals. One Grassmann variable sits at each wall site and carries the insertion. Rescaling it by \(a_x\) removes the amplitude from the insertion and produces a factor which is independent of the sources. The amplitudes are then integrated by a convergent cluster expansion, and the wall correlations of \(\phi\) are those of an Ising model with an additional even interaction of size \(\kappa^{-1}\) and with the original insertion.

\emph{The free critical field} (Section~\ref{sec:cov}). In a mixed representation, momentum along the wall and position across it, the critical quadratic form \(\Top\) satisfies \(-\Top^2=P\Hop\) with \(P\) scalar and \(\Hop\) a second-order difference operator across the strip. The covariance is \(\Top\Hop^{-1}=\int_0^\infty\Top e^{-\eta\Hop}\dd\eta\). Splitting the integral over \(\eta\) gives the scales \(r=2^h\). The bounds follow from a sectorial estimate for \(\Hop\) at complex momentum.

\emph{The flow without sources} (Section~\ref{sec:flow}). The interaction is written as the restriction of a translation-invariant plane kernel plus an edge kernel attached to the walls. Each contracted field gains a factor \(\Gamma^{-1}\) from the weight \(\Gamma^n\) of the norm, and each surviving field gains \(2^{-1/2}\) from the change of scale. The three relevant and marginal plane terms are removed by the choice of \(\beta\), of \(z\) and of a rescaling \(\zeta\) of the field, by Brouwer's theorem. The outcome is that the interaction before the integration of scale \(r\) has norm \(O(\kappa^{-1}r^\theta)\), uniformly in \(L\ge M\).

\emph{The marked spins} (Section~\ref{sec:sources}). Terms with marked spins are bounded without localization. The bounds decay geometrically with the scale. This gives one limit along all cylinders with \(L\ge M\to\infty\), and then \eqref{eq:main} for that limit at a tuned \(\beta_*\).

\emph{Identification} (Sections~\ref{sec:free} and \ref{sec:crit}). The transfer operator along the strip shows that the limit is the free state on \(\HH\). At \(\beta_*\) its wall pair correlation decays like \(1/n\). Below \(\beta_c\) this contradicts finite susceptibility, and above \(\beta_c\) it contradicts a uniform lower bound obtained from crossings of boxes. So \(\beta_*=\beta_c(\kappa)\).

\medskip
\emph{Conventions.} Constants \(c,C>0\) may change from line to line. They never depend on \(L,M\), on the scale, on the marked sites or on \(\kappa\). The dependence on the degree weight \(\Gamma\) and on \(\theta\) is indicated when it matters. We always take \(L\) even and \(L\ge M\ge2\), \(L\ge4\). Sites are written \(v=(x,j)\), with \(j\) the row, and \(e_1,e_2\) are the unit vectors. On the cylinder \(|x|_L\) is the distance from \(x\) to \(L\Z\).

\section{Integration of the amplitudes}\label{sec:grass}

\subsection{The Grassmann integral on the cylinder}

Let \(\cC=\cC_{L,M}=(\Z/L\Z)\times\{1,\dots,M\}\) with its nearest-neighbour edges. Row \(1\) is the wall and row \(M\) the opposite wall. With each site \(v\) we associate four Grassmann variables \(\bar H_v,H_v,\bar V_v,V_v\), collectively \(\Phi\). For weights \(t_e\), one for each edge, let
\begin{multline}\label{eq:S}
 S_{(t_e)}(\Phi)=\sum_{v}\big[t_{\{v,v+e_1\}}\bar H_vH_{v+e_1}+t_{\{v,v+e_2\}}\bar V_vV_{v+e_2}\\
 +\bar H_vH_v+\bar V_vV_v+\bar V_v\bar H_v+V_v\bar H_v+H_v\bar V_v+V_vH_v\big],
\end{multline}
where \(H_{(L+1,j)}=-H_{(1,j)}\) and \(V_{(x,M+1)}=0\). We write \(S_{t_1,t_2}\) if the weight is \(t_1\) on all horizontal and \(t_2\) on all vertical edges.

\begin{lemma}\label{le:kast}
Let \(J_e\in\R\) for every edge \(e\) of \(\cC\), and let \(y_1,\dots,y_m\), \(m\) even, be distinct sites of row \(1\) with coordinates \(L\ge x_1>\dots>x_m\ge1\). For a suitable fixed order of the Berezin measure \(D\Phi\),
\begin{equation}\label{eq:kast}
 \sum_{\sigma\in\{\pm1\}^{\cC}}\sigma_{y_1}\cdots\sigma_{y_m}\,e^{\sum_{e=vv'}J_e\sigma_v\sigma_{v'}}
 =2^{LM}\prod_e\cosh J_e\int D\Phi\;e^{S_{(\tanh J_e)}(\Phi)}\,V_{y_1}\cdots V_{y_m}.
\end{equation}
\end{lemma}

This is the classical representation of the Ising model by Grassmann variables, see \cite{MW,Sam} and, in the present notation and with the insertions at the wall, \cite[Section~2.1]{CGG}. There the couplings depend only on the direction of the edge. The derivation uses the edge weights multiplicatively and fixes all signs by the geometry, so it holds edge by edge. The order from right to left makes all signs of the insertions positive.

We write a spin of the \(\phi^4\) model as \(\phi_v=a_v\sigma_v\) with \(a_v=|\phi_v|\) and \(\sigma_v=\pm1\), and put
\[
 a_v=1+\eps u_v,\qquad \eps=\kappa^{-1/2}\le1,\qquad\tau=\tanh\beta .
\]
Under the single-site weight, \(\sigma_v\) is uniform and independent of \(u_v\), and since \(\kappa(\phi^2-1)^2=u^2(2+\eps u)^2\), the density of \(u_v\) is proportional to
\begin{equation}\label{eq:ulaw}
 \1_{\{u>-1/\eps\}}\,e^{-u^2(2+\eps u)^2}\le e^{-u^2}.
\end{equation}
Let \(\E\) be the expectation over independent variables \(u_v\) with this law. The normalizing constant is bounded below, all exponential moments \(\E e^{s|u|+s'u^2}\), \(s'<1\), are bounded uniformly in \(\eps\le1\), and \(|\E u|\le C\eps\) because \(|e^{-u^2(2+\eps u)^2}-e^{-4u^2}|\le C\eps(1+|u|)^4e^{-u^2}\) for \(u>-1/\eps\).

\begin{proposition}\label{pr:rep}
For an edge \(e=\{v,v'\}\) let \(E_e\) be its bilinear, \(\bar H_vH_{v+e_1}\) or \(\bar V_vV_{v+e_2}\), and put
\begin{equation}\label{eq:Q}
 d_e=\beta(a_va_{v'}-1),\qquad \cQ_e=\cosh d_e+\big(\tau+(1-\tau^2)E_e\big)\sinh d_e .
\end{equation}
For a site \(y\) of row \(1\) let \(\rho_y=\bar V_yV_y+V_y\bar H_y+V_yH_y\). Then, for \(y_1,\dots,y_m\) as in Lemma~\ref{le:kast},
\begin{equation}\label{eq:rep}
 \Big\langle\prod_{i=1}^m\phi_{y_i}\Big\rangle_{\cC}
 =\frac{\int D\Phi\,e^{S_{\tau,\tau}(\Phi)}\,\Xi(\Phi)\,V_{y_1}\cdots V_{y_m}}{\int D\Phi\,e^{S_{\tau,\tau}(\Phi)}\,\Xi(\Phi)},\qquad
 \Xi=\E\Big[\prod_e\cQ_e\prod_{y=(x,1)}\big(1+\eps u_y(1-\rho_y)\big)\Big].
\end{equation}
\end{proposition}
\begin{proof}
At fixed amplitudes the signs form an Ising model with couplings \(J_e=\beta a_va_{v'}=\beta+d_e\). We apply \eqref{eq:kast}. Since \(E_e^2=0\),
\[
 \cosh(\beta+d_e)\,e^{\tanh(\beta+d_e)E_e}=\cosh(\beta+d_e)+\sinh(\beta+d_e)E_e=\cosh\beta\;e^{\tau E_e}\cQ_e .
\]
The factors \(e^{\tau E_e}\) together with the terms of \eqref{eq:S} without edge weights give \(e^{S_{\tau,\tau}}\). The insertion is \(\prod_ia_{y_i}V_{y_i}\).

There is no row \(0\), so for \(y\) in row \(1\) the variable \(V_y\) occurs in \(S\) only in \(\rho_y\), and it occurs in none of the \(E_e\). Substitute \(V_y=V_y'/a_y\) at every site \(y\) of row \(1\). (The amplitudes are positive almost surely.) The Berezin rule \(\mathrm dV_y=a_y\,\mathrm dV'_y\) and \(\rho_y^2=0\) give the factor
\[
 a_y\,e^{(a_y^{-1}-1)\rho_y'}=a_y+(1-a_y)\rho_y'=1+\eps u_y(1-\rho'_y),
\]
and the insertion becomes \(\prod_iV'_{y_i}\) with coefficient one. We drop the primes and take the expectation over the amplitudes.
\end{proof}

Thus \(\Xi\) does not depend on the marked sites, and the insertion is that of the Ising model.

\subsection{The cluster expansion}

We use the norm \(\norm{\cdot}\) on the Grassmann algebra given by the sum of the absolute values of the coefficients of the monomials. It is submultiplicative. For a set of sites \(A\) of \(\Z^2\) let \(D(A)\) be the smallest number of edges of a connected subgraph of \(\Z^2\) that contains \(A\). For sites in the \emph{closed cylinder} \(\bar\cC=(\Z/L\Z)\times\{0,\dots,M+1\}\) let \(D_e(A)\) be the smallest number of edges of a connected subgraph of \(\bar\cC\) that contains \(A\) and a site of row \(0\) or row \(M+1\).

\emph{Folding.} Let \(K\) be a translation-invariant formal sum of monomials of even degree on \(\Z^2\). We define \(\Pi K\) as the polynomial on \(\cC\) obtained as follows. From each orbit of monomials under translations take all vertical translates for which every site lies in the rows \(1,\dots,M\), and for each of them the horizontal translates by \(0,\dots,L-1\). Then replace each variable at \((x+nL,j)\), \(1\le x\le L\), by \((-1)^n\) times the variable at \((x,j)\). Because the degree is even, the result does not depend on the choice of the period of horizontal translates. The seam in \eqref{eq:S} is of this form.

\begin{lemma}\label{le:cluster}
There is \(b_0>0\) and for all \(A,c\ge1\) there are \(\kappa_1,C\) such that for \(\kappa\ge\kappa_1\) and \(|\beta-\beta_I|\le b_0\) the following holds. One has \(\Xi=\mathrm{const}\cdot e^{W_\cC}\) with a positive constant and
\begin{equation}\label{eq:Wsplit}
 W_\cC=\Pi W_\infty+W^{e}_\cC .
\end{equation}
Here \(W_\infty\) is a translation-invariant even polynomial on \(\Z^2\) that depends only on \(\kappa,\beta\), and \(W^e_\cC\) is invariant under horizontal translations. Denoting the coefficient of a monomial \(w\) by the name of the polynomial, its degree by \(n\) and its set of sites again by \(w\),
\begin{equation}\label{eq:Wbounds}
 \sum_{w\ \mathrm{mod}\ \Z^2}|W_\infty(w)|\,A^ne^{cD(w)}\le C\kappa^{-1},\qquad
 \sum_{w\ \mathrm{mod}\ \mathrm{horizontal}}|W^e_\cC(w)|\,A^ne^{cD_e(w)}\le C\kappa^{-1}.
\end{equation}
The first sum runs over orbits under all translations, the second over orbits under horizontal translations. \(W_\infty\) is continuous in \(\beta\) in the first norm. For each fixed monomial \(w\) on \(\HH\), the coefficient \(W_\cC(w)\) converges as \(M\to\infty\) with \(L\ge M\).
\end{lemma}
\begin{proof}
Write the product in \eqref{eq:rep} as \(\prod_i(1+f_i)\), where \(f_e=\cQ_e-1\) for an edge and \(f_y=\eps u_y(1-\rho_y)\) for a site of row \(1\). Call two factors adjacent if they share a site. From \eqref{eq:Q}, \(\norm{f_e}\le C|d_e|e^{|d_e|}\), and \(|d_e|\le\beta\eps(|u_v|+|u_{v'}|)+\beta\eps^2|u_vu_{v'}|\). Every site lies in at most five factors. Hence, for a connected set \(P\) of factors, independence of the \(u_v\) gives
\[
 \rho(P):=\E\prod_{i\in P}f_i,\qquad
 \norm{\rho(P)}\le(C\eps)^{|P|}\prod_{v}\E\big[(1+|u_v|)^{5}e^{4\beta\eps|u_v|+2\beta\eps^2u_v^2}\big]\le(C\eps)^{|P|},
\]
where \(v\) runs over the at most \(|P|+1\) sites of \(P\), and \(\kappa\) is large. For a single factor, \(\E d_e=O(\eps\,\E u)+O(\eps^2)=O(\eps^2)\), \(\E d_e^2=O(\eps^2)\) and \(\eps\E u=O(\eps^2)\), so \(\norm{\rho(P)}\le C\eps^2\) if \(|P|=1\).

By independence, \(\Xi=\sum\prod_j\rho(P_j)\) over families of connected sets that are pairwise not adjacent. The \(\rho(P)\) are even, hence commute. The number of connected sets with \(n\) factors that contain a given one is at most \(C^n\). So the criterion of \cite{KP} holds for small \(\eps\), even after multiplying each \(\rho(P)\) by \(\Lambda^{|P|}\) for a fixed \(\Lambda\), and
\[
 \log\Xi=\sum_X\Psi(X),\qquad \Psi(X)=\phi^{\mathsf T}(X)\prod_{P\in X}\rho(P),\qquad
 \sum_{X\ni v}\norm{\Psi(X)}\,\Lambda^{N(X)}\le C_\Lambda\,\eps^2 .
\]
Here \(X\) runs over the clusters of the expansion, \(N(X)=\sum_{P\in X}|P|\), and the last bound uses that a cluster with \(N(X)=1\) has norm \(O(\eps^2)\) and one with \(N(X)\ge2\) has norm at most \((C\eps)^{N(X)}\) before summation. The union of the factors of \(X\) is a connected graph with at most \(N(X)\) edges, and all monomials in \(\Psi(X)\) have degree \(n\le2N(X)\).

Let \(W_\infty\) be the sum of the nonconstant monomials of all \(\Psi(X)\) with \(X\) a cluster of edge factors of \(\Z^2\). Its first bound in \eqref{eq:Wbounds} follows with \(\Lambda=A^2e^{c}\). For the cylinder, consider first the clusters with \(N(X)<L/2\) and without wall factors. They lift to \(\Z^2\), uniquely up to horizontal translations by \(L\), with the same value, and the seam convention agrees with folding. They are exactly the clusters of \(\Z^2\) with \(N(X)<L/2\) that lie in the rows \(1,\dots,M\). Therefore \(W^e_\cC=W_\cC-\Pi W_\infty\) is a sum of three kinds of terms.
\begin{enumerate}
\item Clusters on \(\cC\) that contain a wall factor. Then \(D_e(w)\le N(X)+1\), and we fix the horizontal position of the wall factor.
\item Clusters of \(\Z^2\) with \(N(X)<L/2\) that leave the rows \(1,\dots,M\), restricted to their monomials with all sites in these rows. For each cluster modulo translations there are at most \(2N(X)+2\) such vertical translates. Projecting the part outside the rows \(0,\dots,M+1\) onto these rows and folding shows \(D_e(w)\le N(X)+1\).
\item Clusters of \(\Z^2\) or of \(\cC\) with \(N(X)\ge L/2\). There are at most \(M\le L\le2N(X)\) vertical positions, and \(D_e(w)\le N(X)+M\le3N(X)\).
\end{enumerate}
In each case the number of positions and the weight \(A^ne^{cD_e}\) are at most \(C\Lambda^{N(X)/2}\) for a suitable \(\Lambda=\Lambda(A,c)\). This gives the second bound. Continuity in \(\beta\) holds for each \(\rho(P)\) by dominated convergence and for the sums by uniform convergence. For a fixed monomial, all clusters that contribute contain a given site, and those with \(N(X)\le N\) do not depend on \(L,M\) once \(M>2N+C\). This proves the last claim. The constant is positive since it is the exponential of a real number.
\end{proof}

\subsection{Critical and massive variables}\label{sec:cv}

For functions on \(\Z/L\Z\) with antiperiodic extension we use
\[
 \psi_x=\frac1L\sum_{k\in D_L}e^{-ikx}\psi(k),\qquad D_L=\Big\{\frac{\pi(2n-1)}L:\ n=1-\tfrac L2,\dots,\tfrac L2\Big\}.
\]
In \(S_{\tau,\tau}\) the horizontal variables occur, in each row, in the form
\[
 \frac1L\sum_{k}\Big[(1+\tau e^{-ik})\bar H(-k)H(k)-\bar H(-k)(\bar V+V)(k)-(\bar V-V)(-k)H(k)\Big].
\]
We therefore change variables from \(\Phi\) to \((\phi_\pm,\xi_\pm)\) by \(\bar V=\phi_+\), \(V=\phi_-\) and
\begin{equation}\label{eq:cv}
 \bar H(k)=\xi_+(k)+\frac{\phi_+(k)-\phi_-(k)}{1+\tau e^{ik}},\qquad
 H(k)=\xi_-(k)+\frac{\phi_+(k)+\phi_-(k)}{1+\tau e^{-ik}} .
\end{equation}
In position space the two quotients are the convolutions
\begin{equation}\label{eq:filters}
 \sum_{n\ge0}(-\tau)^n(\phi_+-\phi_-)_{x-n},\qquad \sum_{n\ge0}(-\tau)^n(\phi_++\phi_-)_{x+n}
\end{equation}
with antiperiodic extension. The change of variables has Jacobian one. Completing the square gives \(S_{\tau,\tau}=S_m+S_c^{\tau,\tau}\), where, with the row index \(j\) suppressed in the first sum,
\begin{align}
 S_m&=\sum_{j}\frac1L\sum_k(1+\tau e^{-ik})\,\xi_+(-k)\xi_-(k),\label{eq:Sm}\\
 S_c^{t_1,t_2}&=\frac1{2L}\sum_k\big(\phi(-k),A^{t_1,t_2}(k)\phi(k)\big),\qquad
 A^{t_1,t_2}=\begin{pmatrix}-i\Delta&-b+t_2\cT\\ b-t_2\cT^{\mathsf T}&i\Delta\end{pmatrix}.\label{eq:Sc}
\end{align}
Here \(\phi=(\phi_+,\phi_-)\), each component is a vector indexed by the rows \(1,\dots,M\), the bracket is bilinear, \((\cT f)(j)=f(j+1)\) with \(f(M+1)=0\), and
\begin{equation}\label{eq:symbols}
 P=1+t_1^2+2t_1\cos k,\qquad \Delta=\frac{2t_1\sin k}{P},\qquad b=\frac{1-t_1^2}{P}.
\end{equation}
For the coefficient of \(\phi_+(-k)\phi_-(k)\) in one row one uses \(1-\frac{1}{1+t_1e^{ik}}-\frac1{1+t_1e^{-ik}}=-b\).

The inserted variable \(V_y=\phi_{-,y}\) is critical. We rescale the critical field and compare with a critical action whose parameters differ from \(\tau\). For real \(z\) near \(z_I\) and \(\zeta\) near \(1\) put
\begin{equation}\label{eq:tz}
 t=f(z):=\frac{1-z}{1+z},
\end{equation}
replace \(\phi\) by \(\zeta^{-1/2}\phi\), and let \(P_m(\mathrm d\xi)\) and \(P_c(\mathrm d\phi)\) be the normalized Grassmann Gaussian integrals with weights \(e^{S_m}\) and \(e^{S_c^{z,t}}\). (The normalizations do not vanish, by \(P>0\) and Section~\ref{sec:cov}.) Then \eqref{eq:rep} becomes
\begin{equation}\label{eq:start}
 \Big\langle\prod_{i=1}^m\phi_{y_i}\Big\rangle_\cC
 =\zeta^{-m/2}\,\frac{\int P_c(\mathrm d\phi)P_m(\mathrm d\xi)\,e^{\cV(\xi,\phi)}\phi_{-,y_1}\cdots\phi_{-,y_m}}{\int P_c(\mathrm d\phi)P_m(\mathrm d\xi)\,e^{\cV(\xi,\phi)}},
\end{equation}
\begin{equation}\label{eq:V}
 \cV=W_\cC+\zeta^{-1}S_c^{\tau,\tau}-S_c^{z,t},
\end{equation}
with \(W_\cC\) expressed in the new variables. Let
\begin{equation}\label{eq:x}
 \mathbf x=(\beta-\beta_I,\ z-z_I,\ \zeta-1)\in\R^3 .
\end{equation}

\begin{lemma}\label{le:input}
There are \(c_1>0\) and \(x_0>0\) such that for every \(A\ge1\) there are \(\kappa_1,C\) with the following property for \(\kappa\ge\kappa_1\), \(|\mathbf x|\le x_0\). One has \(\cV=\Pi\cV_\infty+\cV^e\), and in the variables \((\xi_\pm,\phi_\pm)\) the bounds \eqref{eq:Wbounds} hold for \(\cV_\infty\) and \(\cV^e\) with \(c=c_1\) and with right sides \(C(\kappa^{-1}+|\mathbf x|)\) and \(C\kappa^{-1}\). The part of \(\cV_\infty\) that comes from \(W_\infty\) is bounded by \(C\kappa^{-1}\), and the rest is quadratic in \(\phi\) and does not contain \(\xi\). \(\cV_\infty\) is continuous in \(\mathbf x\) in this norm. Coefficients of fixed monomials of \(\cV\) converge as \(L\ge M\to\infty\).
\end{lemma}
\begin{proof}
Choose \(c_1\) with \(\tau e^{2c_1}<1\) for all admissible \(\tau\). Inserting \eqref{eq:filters} into a monomial of degree \(n\) produces at most \(4^n\) families of monomials, in which sites are shifted horizontally by \(n_i\) steps with weights \(\tau^{n_i}\). Both \(D\) and \(D_e\) increase by at most \(\sum_in_i\). So the bounds persist with \(A\) replaced by \(CA\) and rate \(c_1\). Horizontal convolutions with antiperiodic signs commute with \(\Pi\).

The symbols \(b\) and \(\Delta\) are analytic and periodic in a strip around the real axis. Hence their Fourier coefficients on \(\Z\) decay exponentially, and those on \(D_L\) are the foldings of the ones on \(\Z\). The vertical bond in \eqref{eq:Sc} is present if and only if both its ends lie in the rows \(1,\dots,M\). So \(\zeta^{-1}S_c^{\tau,\tau}-S_c^{z,t}=\Pi\cQ_\infty\) exactly. The parameters are the same at \(\mathbf x=0\) and the Fourier coefficients depend smoothly on them, with uniform exponential decay for the derivatives. This gives \(C|\mathbf x|\) and continuity. The remaining claims follow from Lemma~\ref{le:cluster}.
\end{proof}

\emph{Reflections.} Let \(\vartheta_1,\vartheta_2\) be the reflections of \(\Z^2\) in the coordinate axes that change the sign of the first and the second coordinate. On the plane consider the linear maps
\begin{align*}
 \Theta_1&:\ \bar H_v\mapsto iH_{\vartheta_1v},\quad H_v\mapsto i\bar H_{\vartheta_1v},\quad \bar V_v\mapsto i\bar V_{\vartheta_1v},\quad V_v\mapsto-iV_{\vartheta_1v},\\
 \Theta_2&:\ \bar H_v\mapsto-i\bar H_{\vartheta_2v},\quad H_v\mapsto iH_{\vartheta_2v},\quad \bar V_v\mapsto iV_{\vartheta_2v},\quad V_v\mapsto i\bar V_{\vartheta_2v}.
\end{align*}
They map \(E_e\) to \(E_{\vartheta e}\) and permute the terms of \eqref{eq:S} without edge weights. For example \(\bar H_vH_{v+e_1}\mapsto-H_{\vartheta_1v}\bar H_{\vartheta_1v-e_1}=\bar H_{\vartheta_1v-e_1}H_{\vartheta_1v}\) under \(\Theta_1\), and \(\bar V_v\bar H_v\mapsto V_{\vartheta_2v}\bar H_{\vartheta_2v}\) under \(\Theta_2\). The law of the amplitudes is invariant under reflections. Hence \(W_\infty\) and the plane versions of \(S_m\), \(S_c\) are invariant. In the new variables,
\begin{equation}\label{eq:refl}
 \Theta_1\phi_{\pm,v}=\pm i\,\phi_{\pm,\vartheta_1v},\quad \Theta_1\xi_{\pm,v}=i\,\xi_{\mp,\vartheta_1v},\qquad
 \Theta_2\phi_{\pm,v}=i\,\phi_{\mp,\vartheta_2v},\quad \Theta_2\xi_{\pm,v}=\mp i\,\xi_{\pm,\vartheta_2v}.
\end{equation}
We use the reflections only on the plane.

\section{The free critical field on the cylinder}\label{sec:cov}

In this section \(z\) lies in a fixed compact neighbourhood of \(z_I\) in \((0,1)\), \(t=f(z)\), and constants are uniform in \(z\) and in \(L\ge M\ge2\), \(L\) even. We study the covariance of \(P_c\), that is
\begin{equation}\label{eq:cov}
 g_{\omega\omega'}\big((x,j),(x',j')\big)=\int P_c(\mathrm d\phi)\,\phi_{\omega,(x,j)}\phi_{\omega',(x',j')}
 =\frac1L\sum_{k\in D_L}e^{-ik(x-x')}\big[-A^{z,t}(k)^{-1}\big]_{(\omega,j),(\omega',j')} .
\end{equation}

\subsection{The square of the action}

Put
\begin{equation}\label{eq:uv}
 u=(1-z)^2,\quad v=(1-t)^2,\quad \gamma=\frac{2z}{(1+z)^2}\le\frac12,\quad B(k)=1-\gamma(1-\cos k),
\end{equation}
and let \(\Top(k)=P(k)A^{z,t}(k)\) with \(P=1+z^2+2z\cos k\). By \eqref{eq:symbols} and \(tP=(1-z^2)B\),
\begin{equation}\label{eq:T}
 \Top=\begin{pmatrix}-2iz\sin k&-(1-z^2)(1-B\cT)\\(1-z^2)(1-B\cT^{\mathsf T})&2iz\sin k\end{pmatrix}.
\end{equation}

\begin{lemma}\label{le:square}
One has \(\Top^2=-P\,\Hop\), where \(\Hop=\Hop^+\oplus\Hop^-\) acts separately on the two components by
\begin{equation}\label{eq:H}
 \Hop^\pm=2v(1-\cos k)+u\big(2-\cT-\cT^{\mathsf T}-B\,e_\pm e_\pm^{\mathsf T}\big),\qquad e_+=e_M,\ e_-=e_1 .
\end{equation}
\(\Top\) and \(\Hop\) commute, \(\Hop\) is a symmetric matrix, positive definite for real \(k\), and \(-A^{z,t}(k)^{-1}=\Top\Hop^{-1}\).
\end{lemma}
\begin{proof}
The off-diagonal blocks of \(\Top^2\) vanish. The upper diagonal block is \(-4z^2\sin^2k-(1-z^2)^2(1-B\cT)(1-B\cT^{\mathsf T})\), and \(\cT\cT^{\mathsf T}=1-e_Me_M^{\mathsf T}\). Since \(Pu=(1-z^2)^2B\), the terms with \(\cT\), \(\cT^{\mathsf T}\) and \(e_Me_M^{\mathsf T}\) agree with those of \(-P\Hop^+\). The scalar terms agree if
\[
 4z^2\sin^2k+(1-z^2)^2(1+B^2)=2Pv(1-\cos k)+2(1-z^2)^2B .
\]
With \(v=4z^2/(1+z)^2\), \(P=(1+z)^2B\) and \(1-B=\gamma(1-\cos k)\), both sides differ from \(2(1-z^2)^2B\) by \(8z^2B(1-\cos k)\). For the left side this is the identity
\[
 1+\cos k+\frac{(1-z)^2}{(1+z)^2}(1-\cos k)=2-\frac{4z}{(1+z)^2}(1-\cos k).
\]
The other block is the same with \(\cT\) and \(\cT^{\mathsf T}\) exchanged. \(\Top\) commutes with \(\Top^2\). For positivity see \eqref{eq:form}. Finally \(A^{-1}=P\,\Top^{-1}=-\Top\Hop^{-1}\).
\end{proof}

For real \(k\) the quadratic form of \(\Hop^-\) is
\begin{equation}\label{eq:form}
 \mathfrak h_k(f)=2v(1-\cos k)\norm f^2+u\Big[\sum_{j=1}^{M-1}|f(j+1)-f(j)|^2+|f(M)|^2+\gamma(1-\cos k)|f(1)|^2\Big],
\end{equation}
and that of \(\Hop^+\) is the same with \(f(1)\) and \(f(M)\) exchanged. Because of the term \(|f(M)|^2\), \(\norm f^2\le CM^2\mathfrak h_k(f)\). So for \(|k|\le\pi\)
\begin{equation}\label{eq:lower}
 \mathfrak h_k(f)\ge c(k^2+M^{-2})\norm f^2 .
\end{equation}

\emph{The closed rows.} We extend a vector \(f=(f_+,f_-)\) to the rows \(0\) and \(M+1\) by
\begin{equation}\label{eq:closure}
 f_+(0)=0,\qquad f_-(0)=B(k)f_-(1),\qquad f_-(M+1)=0,\qquad f_+(M+1)=B(k)f_+(M),
\end{equation}
and the field \(\phi\) in the same way. In position space,
\begin{equation}\label{eq:closurex}
 \phi_{-,(x,0)}=(1-\gamma)\phi_{-,(x,1)}+\tfrac\gamma2\big(\phi_{-,(x-1,1)}+\phi_{-,(x+1,1)}\big),
\end{equation}
and similarly for \(\phi_+\) in row \(M+1\). For the extended \(f\),
\begin{equation}\label{eq:Hdiff}
 (\Hop f)(j)=2v(1-\cos k)f(j)-u\big(f(j+1)-2f(j)+f(j-1)\big),\qquad1\le j\le M .
\end{equation}
So \(\Hop\) is a second-order difference operator without boundary terms. The variables in the rows \(0\) and \(M+1\) are abbreviations for linear combinations of physical ones. All covariances are extended accordingly in both arguments.

\subsection{Scales}

Let \(h_*=-\lfloor\log_2M\rfloor\), \(r=2^h\), and
\begin{equation}\label{eq:scales}
 I_0=[0,1],\qquad I_h=[\tfrac14r^{-2},r^{-2}]\ (h_*<h<0),\qquad I_{h_*}=[\tfrac14r^{-2},\infty)\ \text{at }r=2^{h_*} .
\end{equation}
By Lemma~\ref{le:square},
\begin{equation}\label{eq:gh}
 g=\sum_{h=h_*}^0g^{(h)},\qquad
 g^{(h)}\big((x,j),(x',j')\big)=\frac1L\sum_{k\in D_L}e^{-ik(x-x')}\int_{I_h}\big(\Top e^{-\eta\Hop}\big)(j,j')\dd\eta .
\end{equation}
At the last scale the integral over \(\eta\) extends to infinity, and \(1/M\le2^{h_*}<2/M\).

\begin{lemma}\label{le:semi}
There are \(c_0,c,C>0\) such that the following holds for \(h_*\le h\le0\), \(r=2^h\), \(\eta\in I_h\), \(\delta=c_0r\), \(k=p+iy\) with \(|p|\le\pi\), \(|y|\le\delta\), and for both signs \(\psi(j)=\pm\delta j\). For every vector \(f\) and \(F=e^{-\eta\Hop(k)}e^{-\psi}f\), extended by \eqref{eq:closure}, and for \(0\le s\le3\),
\begin{equation}\label{eq:semi}
 \big\|e^{\psi}\,\Hop^nF\big\|\le C(1+\eta)^{-n}\cE\,,\qquad
 \sup_j\,\big|e^{\psi(j)}(\partial^sF)(j)\big|\le C(1+\eta)^{-\frac14-\frac s2}\cE,\qquad
 \cE=e^{-c(p^2+r^2)\eta}\norm f ,
\end{equation}
where \(0\le n\le2\), \(\partial F(j)=F(j+1)-F(j)\), and \(j\) runs over the rows with \(0\le j\le j+s\le M+1\). Moreover \(\|e^\psi\Top F\|\le C(1+\eta)^{-1/2}\cE\).
\end{lemma}

The proof uses the assumption on \(\eta\) only through \(\delta^2\eta\le1\) and \(\eta\le M^2\) if \(h>h_*\), and not at all if \(h=h_*\). So \(\eta\) may be replaced by a fixed fraction of it.
\begin{proof}
\emph{Form bound.} Let \(\Hop_\psi=e^\psi\Hop(k)e^{-\psi}\) and let \(\mathfrak h=\mathfrak h_p\) be the form of \(\Hop(p)\). We claim
\begin{equation}\label{eq:formdiff}
 \big|\ang{g,(\Hop_\psi-\Hop(p))f}\big|\le C\delta\big(\mathfrak h(f)^{1/2}\norm g+\norm f\,\mathfrak h(g)^{1/2}\big)+C\delta^2\norm f\norm g .
\end{equation}
Indeed \(|\cos(p+iy)-\cos p|\le C(\delta^2+\delta|\sin p|)\) and \(|\sin p|\,\norm f\le C\mathfrak h(f)^{1/2}\). This covers the scalar term and the term with \(B\). For \(\psi(j)=\delta j\) the hopping terms change by
\[
 -u\big[(\cosh\delta-1)(\cT+\cT^{\mathsf T})-\sinh\delta\,(\cT-\cT^{\mathsf T})\big],\qquad
 \ang{g,(\cT-\cT^{\mathsf T})f}=\sum_{j=1}^{M-1}\big[\overline{g(j)}\,\partial f(j)-\overline{\partial g(j)}\,f(j)\big],
\]
which gives \eqref{eq:formdiff}. The other sign is the same.

\emph{Semigroup.} Let first \(h>h_*\). By \eqref{eq:formdiff} there is \(C_2\) such that \(\mathsf A=\Hop_\psi+C_2\delta^2\) satisfies \(\mathrm{Re}\ang{f,\mathsf Af}\ge\frac12\mathfrak h(f)+\delta^2\norm f^2\) and \(|\mathrm{Im}\ang{f,\mathsf Af}|\le C\,\mathrm{Re}\ang{f,\mathsf Af}\). By \eqref{eq:lower} the same holds, with other constants, for \(\mathsf A-cp^2\). So the numerical range of \(\mathsf A-cp^2\) lies in a fixed sector of half-angle less than \(\pi/2\), and the resolvent bound by the distance to the sector gives \(\|\mathsf A^ne^{-\eta\mathsf A}\|\le C\eta^{-n}e^{-cp^2\eta}\) for \(n\le2\), after \(c\) is decreased. Since \(\delta^2\eta\le1\) and \(\norm{\Hop_\psi}\le C\), the first bound of \eqref{eq:semi} follows for \(h>h_*\). If \(h=h_*\), then \(\delta\le2c_0/M\), and by \eqref{eq:lower} and \eqref{eq:formdiff} we may choose \(c_0\) so small that \(\mathrm{Re}\ang{f,\Hop_\psi f}\ge\frac12\mathfrak h(f)\) and \(|\mathrm{Im}\ang{f,\Hop_\psi f}|\le C\mathfrak h(f)\). The same argument applied to \(\Hop_\psi-c(p^2+M^{-2})\) gives the bound for all \(\eta\ge0\).

\emph{First differences in \(\ell^2\).} Put \(G=e^\psi F\) on the rows \(1,\dots,M\). The lower bounds on the real parts give \(\mathfrak h(G)\le C\norm G(\norm{\Hop_\psi G}+\delta^2\norm G)\). In the case \(h>h_*\) we have \(\delta^2\le C(1+\eta)^{-1}\). For \(h=h_*\) the term with \(\delta^2\) is absent. So \(\mathfrak h(G)\le C(1+\eta)^{-1}\cE^2\). This bounds the differences \(\partial F\) between the rows \(1,\dots,M\) in the weighted norm, because \(e^{\psi(j)}\partial F(j)=\partial G(j)+O(\delta)|G(j+1)|\) and \(\delta\,\cE\le C(1+\eta)^{-1/2}\cE\), after a decrease of \(c\) in \(\cE\) at the last scale. At the end where \eqref{eq:closure} prescribes the value zero, the difference is \(\pm F\) at the adjacent row and is bounded by \(\mathfrak h(G)^{1/2}\). At the other end, for example for \(F_-\) at row \(0\), it is \((1-B(k))F(1)\) with \(|1-B(k)|\le\gamma(1-\cos p)+C(\delta^2+\delta|\sin p|)\), and this is again at most \(C(\mathfrak h(G)^{1/2}+\delta\norm G)\). So
\begin{equation}\label{eq:l2diff}
 \Big(\sum_{j=0}^{M}\big|e^{\psi(j)}\partial F(j)\big|^2\Big)^{1/2}\le C(1+\eta)^{-1/2}\cE .
\end{equation}

\emph{Second differences.} By \eqref{eq:Hdiff}, for \(1\le j\le M\),
\begin{equation}\label{eq:second}
 u\,\partial^2F(j-1)=2v(1-\cos k)F(j)-(\Hop F)(j),
\end{equation}
and \(|1-\cos k|\le C(p^2+\delta^2)\). Hence the weighted \(\ell^2\) norm of \(\partial^2F\) is at most \(C(1+\eta)^{-1}\cE\).

\emph{Pointwise bounds.} Each component of \(F\) vanishes in one of the rows \(0,M+1\). Summing \(|G(i)|^2-|G(i-1)|^2\) from that end gives \(\sup|G|^2\le C\norm G\,(\norm{\partial G}+|G(1)|+|G(M)|)\), where the last two terms are needed only at the end with value zero. So \(\sup|G|\le C(1+\eta)^{-1/4}\cE\). For the \(M+1\) numbers \(\partial F(j)\), \(0\le j\le M\), we use \(\sup|a|^2\le2\norm a\norm{\partial a}+\norm a^2/(M+1)\) for the weighted sequence. The first term is at most \(C(1+\eta)^{-3/2}\cE^2\). So is the second, because \(\eta\le CM^2\) for \(h>h_*\), and because \(M^{-1}e^{-cr^2\eta}\le C(1+\eta)^{-1/2}e^{-cr^2\eta/2}\) at the last scale. The case \(s=2\) follows from \eqref{eq:second}, applying the case \(s=0\) to \(F\) and to \(\Hop F=e^{-\eta\Hop/2}(\Hop e^{-\eta\Hop/2}e^{-\psi}f)\). For \(s=3\) take one difference of \eqref{eq:second} between two rows in \(\{1,\dots,M\}\) and apply the case \(s=1\).

\emph{The operator \(\Top\).} One has \(|\sin k|\le C(|p|+\delta)\), and in terms of the extension \eqref{eq:closure}
\[
 \big((1-B\cT)f_-\big)(j)=-\partial f_-(j)+(1-B)f_-(j+1),\qquad
 \big((1-B\cT^{\mathsf T})f_+\big)(j)=\partial f_+(j-1)+(1-B)f_+(j-1).
\]
So the last claim follows from \eqref{eq:l2diff}.
\end{proof}

\subsection{Decay and Gram bounds}

A \emph{field label} \(f=(\omega,v,\mathbf e)\) consists of a species \(\omega=\pm\), a site \(v\) and a list \(\mathbf e\) of \(q(f)\le2\) directions. It denotes the forward difference \(\phi_f=\partial_{\mathbf e}\phi_\omega(v)\). The sites that occur in this difference form its \emph{stencil}. On the cylinder the stencil has to lie in the rows \(0,\dots,M+1\). We write \(g^{(h)}(f,f')\) for the corresponding differences of \(g^{(h)}\) and \(|v|_{\cC}=|x|_L+|j|\).

\begin{proposition}\label{pr:decay}
There are \(c,C>0\) such that for \(h_*\le h\le0\), \(r=2^h\), and all field labels with sites \(v,v'\),
\begin{equation}\label{eq:decay}
 |g^{(h)}(f,f')|\le C\,r^{1+q(f)+q(f')}\,e^{-cr|v-v'|_\cC} .
\end{equation}
There are vectors \(\mathcal A_f,\mathcal B_f\) in a Hilbert space with \(g^{(h)}(f,f')=\ang{\mathcal A_f,\mathcal B_{f'}}\) and
\begin{equation}\label{eq:gram}
 \norm{\mathcal A_f}+\norm{\mathcal B_f}\le C\,r^{\frac12+q(f)} .
\end{equation}
The same holds for the plane covariances \(g^{(h)}_\infty\), \(h\le0\), given by \eqref{eq:gh} with \(I_h=[\frac14r^{-2},r^{-2}]\) for all \(h<0\), with \(\frac1L\sum_k\) replaced by \(\frac1{2\pi}\int_{-\pi}^\pi\mathrm dk\) and with \(\Hop,\Top\) replaced by the corresponding operators on \(\ell^2(\Z)\) without boundary.
\end{proposition}
\begin{proof}
Write \(\Top e^{-\eta\Hop}=e^{-\eta\Hop/3}\cdot\Top e^{-\eta\Hop/3}\cdot e^{-\eta\Hop/3}\). Let \(s,s'\le2\) be the numbers of vertical differences. By \eqref{eq:semi} for the left factor, by the bound for \(\Top\) for the middle one, and by duality and \(\Hop^{\mathsf T}=\Hop\) for the right one,
\[
 \big|\partial^s_j\partial^{s'}_{j'}(\Top e^{-\eta\Hop(k)})(j,j')\big|\le C(1+\eta)^{-1-\frac{s+s'}2}e^{-c(p^2+r^2)\eta}e^{-\delta|j-j'|} .
\]
Here we chose the sign of \(\psi\) according to the sign of \(j-j'\), and constants change since \(\eta/3\) is used in place of \(\eta\). A horizontal difference multiplies by \(e^{-ik}-1\) or its conjugate, which is bounded by \(C(|p|+\delta)\) and gives another factor \(C(1+\eta)^{-1/2}\). The kernel is entire and \(2\pi\)-periodic in \(k\). Poisson summation gives
\[
 \frac1L\sum_{k\in D_L}e^{-ikx}K(k)=\sum_{n\in\Z}(-1)^n\frac1{2\pi}\int_{-\pi}^\pi e^{-ik(x+nL)}K(k)\dd k .
\]
Shift the contour in the \(n\)-th integral to \(\mathrm{Im}\,k=\mp\delta\). The integral over \(p\) yields \(C(1+\eta)^{-1/2}\), and the sum over \(n\) is at most \(Ce^{-\delta|x|_L}\) because \(\delta L\ge c_0r M\ge c_0\). With \(q=q(f)+q(f')\) the integrand in \(\eta\) is therefore bounded by \(C(1+\eta)^{-\frac32-\frac q2}e^{-cr^2\eta}e^{-\delta|v-v'|_\cC}\), and its integral over \(I_h\) is at most \(Cr^{1+q}e^{-\delta|v-v'|_\cC}\).

For the second claim note that \(\Top(k)^*=-\Top(k)\) for real \(k\). So \(|\Top|=(P\Hop)^{1/2}\) and \(\Top=U|\Top|\) with \(U\) unitary and commuting with \(\Hop\). Let \(\ell_f(k)\) be the vector with \(\partial_{\mathbf e}F_\omega(j)=\ang{\overline{\ell_f(k)},F}\), including the closure and the factors \(e^{-ik}-1\). Take \(\mathcal A_f\), \(\mathcal B_f\) to be the functions
\[
 (k,\eta)\mapsto L^{-1/2}e^{\pm ikx}\,|\Top|^{1/2}e^{-\eta\Hop/2}\ell_f(\pm k),
\]
one of them multiplied by \(U\) or \(U^*\), in \(L^2(D_L\times I_h;\C^{2M})\). Their squared norms are
\[
 \frac1L\sum_k\int_{I_h}\ang{\ell_f,|\Top|e^{-\eta\Hop}\ell_f}\dd\eta .
\]
We split the exponential into three factors as before and use \(\||\Top|e^{-\eta\Hop/3}\|\le C(1+\eta)^{-1/2}e^{-c(k^2+r^2)\eta}\). This bounds the integrand by \(C(1+\eta)^{-1-q(f)}e^{-c(k^2+r^2)\eta}\). Finally \(\frac1L\sum_{k\in D_L}e^{-ck^2\eta}\le C(1+\eta)^{-1/2}\): each term with \(k>0\) is at most the average of \(e^{-cp^2\eta}\) over \([k-\frac\pi L,k]\), and similarly for \(k<0\). Integration over \(I_h\) gives \eqref{eq:gram}. On the plane all steps are the same without boundary terms.
\end{proof}

For \(h>h_*\) and at finite distance from the walls the cylinder covariance is close to the one of the plane. For a site \(v=(x,j)\) let \(w(v)=\min(j,M+1-j)\).

\begin{proposition}\label{pr:diff}
There are \(c,C>0\) such that for \(h_*<h\le0\), \(r=2^h\), and field labels whose stencils have horizontal coordinates in \(\Z\) at mutual distance at most \(L/8+8\) and rows in \(\{0,\dots,M+1\}\),
\begin{equation}\label{eq:diff}
 |g^{(h)}(f,f')-g_\infty^{(h)}(f,f')|\le C\,r^{1+q(f)+q(f')}e^{-cr\min(w(v),w(v'))} .
\end{equation}
Here \(g^{(h)}\) is extended antiperiodically in the horizontal coordinates.
\end{proposition}
\begin{proof}
If \(L\le100\), then \(r\) is bounded below and \eqref{eq:decay} suffices. Otherwise, by the proof of Proposition~\ref{pr:decay}, the terms with \(n\ne0\) in the Poisson sum are bounded by \(Cr^{1+q}e^{-crL}\), and \(w\le M\le L\). In the term \(n=0\) keep \(k=p\) real. Let \(\Hop_\infty,\Top_\infty\) be the operators on \(\ell^2(\Z)\). It suffices to show, for \(\eta\in I_h\), \(s,s'\le2\) and \(\ell=\min(w(v),w(v'))\),
\begin{equation}\label{eq:diffk}
 \big|\partial_j^s\partial_{j'}^{s'}\big(\Top e^{-\eta\Hop}-\Top_\infty e^{-\eta\Hop_\infty}\big)(j,j')\big|\le C(1+\eta)^{-1-\frac{s+s'}2}e^{-cp^2\eta}e^{-c\ell/\sqrt{1+\eta}},
\end{equation}
because \(\sqrt{1+\eta}\le C/r\) on \(I_h\), and horizontal differences and the integrals over \(p\) and \(\eta\) are treated as before. Put \(X=(1+\eta)^{-1/2}\). If \(\ell X\le C_0\) this follows from the separate bounds, so let \(\ell X>C_0\) with \(C_0\) large. All rows occurring on the left are then between \(1\) and \(M\), also after \(\Top\) is applied.

Let \(\Kop^\sigma=e^{-\sigma\Hop^-}\), let \(\Kop^\sigma_\infty\) be the kernel of \(e^{-\sigma\Hop_\infty}\), and \(w_s=\Kop_\infty^s(\cdot,j')\). By \eqref{eq:Hdiff} and \eqref{eq:closure}, on the rows \(1,\dots,M\),
\[
 \partial_sw_s=-\Hop^-w_s+u\,e_1\big(w_s(0)-Bw_s(1)\big)+u\,e_M\,w_s(M+1) .
\]
Duhamel's formula gives, for \(1\le j\le M\),
\begin{equation}\label{eq:duhamel}
 \Kop^\eta_\infty(j,j')-\Kop^\eta(j,j')=u\int_0^\eta\Big[\Kop^{\eta-s}(j,1)\big(w_s(0)-Bw_s(1)\big)+\Kop^{\eta-s}(j,M)\,w_s(M+1)\Big]\dd s .
\end{equation}
Lemma~\ref{le:semi} with \(\delta\) replaced by \(c_0(1+\sigma)^{-1/2}\) and \(h>h_*\) (only \(\delta^2\sigma\le1\) was used in that case, and \(\sigma\le M^2\)), together with \(\Kop^\sigma=\Kop^{\sigma/2}\Kop^{\sigma/2}\), gives for \(\Kop=\Kop^\sigma\) and for \(\Kop=\Kop_\infty^\sigma\)
\begin{equation}\label{eq:heat}
 |\partial^s_i\partial_{i'}^{s'}\Kop(i,i')|\le C\,y^{1+s+s'}e^{-cp^2\sigma}e^{-cy|i-i'|},\qquad y=(1+\sigma)^{-1/2},\ s\le3,\ s'\le2 .
\end{equation}
In the first term of \eqref{eq:duhamel} write \(w_s(0)-Bw_s(1)=-\partial w_s(0)+(1-B)w_s(1)\) with \(0\le1-B\le Cp^2\). In the second term \(\Kop^{\eta-s}(j,M)\) is minus a difference in its second argument, since the extension vanishes in row \(M+1\). So after \(\partial_j^{s_1}\partial^{s'}_{j'}\), with \(s_1\le3\), each of the two terms is bounded by a product
\[
 C\,y_1^{\alpha_1}e^{-cy_1(\ell-4)}\;y_2^{\alpha_2}e^{-cy_2(\ell-4)}\;e^{-cp^2\eta},\qquad \alpha_1+\alpha_2=3+s_1+s',
\]
with \(y_1=(1+\eta-s)^{-1/2}\ge X\), \(y_2=(1+s)^{-1/2}\ge X\). In the contribution of \((1-B)w_s(1)\) we have used \(p^2e^{-cp^2\eta}\le CX^2e^{-cp^2\eta/2}\). For \(C_0\) large the function \(y^\alpha e^{-cy\ell/2}\) is decreasing for \(y\ge X\). So the product is at most \(CX^{3+s_1+s'}e^{-cX\ell/2}e^{-cp^2\eta}\). The integral over \(s\) costs \(\eta\le X^{-2}\). Hence
\[
 \big|\partial_j^{s_1}\partial_{j'}^{s'}(\Kop_\infty^\eta-\Kop^\eta)(j,j')\big|\le CX^{1+s_1+s'}e^{-cp^2\eta}e^{-cX\ell/2} .
\]
The operator \(\Hop^+\) is treated in the same way with the roles of the walls exchanged. At rows between \(2\) and \(M-1\) the operators \(\Top\) and \(\Top_\infty\) are the same combination of \(\sin p\), one vertical difference and \(1-B\). This gives one more factor \(X\) and proves \eqref{eq:diffk}.
\end{proof}

\begin{lemma}\label{le:conv}
For each fixed \(h\le0\) and fixed sites of \(\HH\), the covariance \(g^{(h)}_{\cC_{L,M}}\) converges as \(L\ge M\to\infty\). The limits satisfy \eqref{eq:decay} and \eqref{eq:gram}. The plane covariances \(g^{(h)}_\infty(f,f')\) are continuous in \(z\).
\end{lemma}
\begin{proof}
For large \(M\) one has \(h>h_*\), so \(\eta\) ranges over a fixed compact interval. Both blocks of \(\Hop(k)\) and \(\Top(k)\), read from the lower wall, converge strongly to bounded operators on \(\ell^2(\N)\) as \(M\to\infty\). Hence \(\Top e^{-\eta\Hop}\) converges strongly, uniformly for \(\eta\) in the interval. The norms and the derivatives in \(k\) are bounded uniformly in \(M\), so the sums over \(k\in D_L\) converge to integrals. On the plane the kernel is an explicit integral over two momenta with a smooth integrand.
\end{proof}

\subsection{The wall covariance}

\begin{lemma}\label{le:wall}
Let \(\lambda(k)=2\arcsinh\big(\sqrt{v/u}\,\sin(k/2)\big)\) for \(0\le k\le2\pi\). For \(y=(x,1)\), \(y'=(x',1)\), \(n=x-x'\in\{1,\dots,L-1\}\),
\begin{equation}\label{eq:FM}
 g_{--}(y,y')=\frac1L\sum_{k\in D_L}e^{-ikn}\,\frac{2iz\sin k}{(1-z)^2\big[\frac{\sinh((M+1)\lambda(|k|))}{\sinh(M\lambda(|k|))}-B(k)\big]} .
\end{equation}
This is the correlation of two wall spins at distance \(n\) in the Ising model on \(\cC_{L,M}\) with horizontal and vertical couplings \(\arctanh z\) and \(\arctanh t\). As \(L\ge M\to\infty\) it converges to
\begin{equation}\label{eq:Fk}
 I_z(n)=\frac1{2\pi}\int_0^{2\pi}e^{-ikn}F(k)\dd k,\qquad F(k)=\frac{2iz\sin k}{(1-z)^2\big(e^{\lambda(k)}-B(k)\big)},
\end{equation}
and \(I_z\) satisfies \eqref{eq:Iasym}, uniformly in \(z\). In particular \(cn^{-1}\le I_z(n)\le Cn^{-1}\).
\end{lemma}
\begin{proof}
By Lemma~\ref{le:square}, \(g_{--}(y,y')=\frac1L\sum_ke^{-ikn}\,2iz\sin k\,(\Hop^-)^{-1}(1,1)\). The solution of \(\Hop^-f=e_1\) is \(f(j)=a\sinh((M+1-j)\lambda)\), because \(2v(1-\cos k)+2u=2u\cosh\lambda\) by the definition of \(\lambda\). Row \(1\) gives \(ua[\sinh((M+1)\lambda)-B\sinh(M\lambda)]=1\). This proves \eqref{eq:FM}. The second statement is Lemma~\ref{le:kast} with \(J_e=\arctanh z\) and \(\arctanh t\), and with the change of variables \eqref{eq:cv} for \(t_1=z\), since the source \(V_y=\phi_{-,y}\) contains no massive field. By \eqref{eq:decay}, \(\sum_{h\le-J}|g^{(h)}_{--}(y,y')|\le C2^{-J}\) uniformly in \(L\ge M\), so Lemma~\ref{le:conv} gives convergence of \(g_{--}(y,y')\). For fixed \(M\) and \(L\to\infty\), and then \(M\to\infty\), \eqref{eq:FM} tends to \eqref{eq:Fk} by dominated convergence.

We have \(\sqrt{v/u}=(1-t)/(1-z)=2z/(1-z^2)\). The function \(\lambda\) is real analytic near \([0,2\pi]\), positive in the interior and vanishes linearly at both ends, and \(e^\lambda-B>0\) in the interior. So \(F\) extends analytically to a neighbourhood of \([0,2\pi]\), with
\[
 F(0)=\frac{2iz}{(1-z)^2}\cdot\frac{1-z^2}{2z}=i\,\frac{1+z}{1-z}=\frac it,\qquad F(2\pi)=-\frac it .
\]
Integrating by parts twice, \(I_z(n)=\frac1{2\pi}\cdot\frac{F(2\pi)-F(0)}{-in}+O(n^{-2})=\frac1{\pi tn}+O(n^{-2})\). As a limit of correlations of a ferromagnetic Ising model, \(I_z(n)\) is at least \(z^n>0\), the contribution of the path along the wall. This and \eqref{eq:Iasym} give the last claim.
\end{proof}

The free rectangle limit of this Ising model on \(\HH\) gives the same function \(I_z\), by the argument of Section~\ref{sec:free}, which applies without change to spins \(\pm1\).

\section{The flow without marked spins}\label{sec:flow}

We integrate first the massive field and then the critical field scale by scale, starting from \(h=0\). In this section there are no marked spins. The result is Theorem~\ref{th:flow}.

\subsection{Words, norms and folding}

A \emph{word} \(w=(f_1,\dots,f_n)\) is a list of field labels, with monomial \(\phi_w=\phi_{f_1}\cdots\phi_{f_n}\), degree \(n\) and order \(q(w)=\sum_iq(f_i)\). A permutation of the labels changes \(\phi_w\) by a sign, and coefficients change by the same sign, so that \(U(w)\phi_w\) does not depend on the order. All degrees are even and positive unless stated otherwise. \(D(w)\) and \(D_e(w)\) are the lengths \(D\) and \(D_e\) of the union of the stencils.

A \emph{plane kernel} is a real translation-invariant function \(U\) on words on \(\Z^2\). We identify it with the formal polynomial \(\sum_wU(w)\phi_w\). For a word on the cylinder the stencils lie in the rows \(0,\dots,M+1\), and moving one label horizontally by \(L\) changes the sign. An \emph{edge kernel} is a real function \(K\) on such words that is invariant under horizontal translations. It defines a polynomial in the physical fields by the closure relations \eqref{eq:closurex}. For a scale \(r\in(0,1]\) and rates \(\mu,\mu_e>0\) put
\begin{align}
 \norm U_{r,\mu}&=\sum_{w\ \mathrm{mod}\ \Z^2}|U(w)|\,\Gamma^{n}r^{\frac n2+q(w)-2}e^{\mu rD(w)},\label{eq:Pnorm}\\
 \norm K^{e}_{r,\mu_e}&=\frac1L\sum_{w}|K(w)|\,\Gamma^{n}r^{\frac n2+q(w)-1}e^{\mu_erD_e(w)}.\label{eq:Enorm}
\end{align}
The exponents \(2\) and \(1\) are the dimensions of the plane and of the wall. The constant \(\Gamma\ge1\) will be chosen large, depending only on \(\theta\).

The folding \(\Pi\) of Section~\ref{sec:grass} extends to words. A translate of a word is kept if all its stencils lie in the rows \(1,\dots,M\).

The rates are fixed as follows. Let \(c\) be smaller than the constants in the exponents of Propositions~\ref{pr:decay} and \ref{pr:diff} and than \(c_1\) in Lemma~\ref{le:input}. We take \(\mu=c/16\) and \(\mu_e=\mu/100\), and we write \(\norm U_r\) and \(\norm K_r^e\) for the norms with these rates. Constants in this section do not depend on \(\Gamma\) unless indicated by a subscript.

\subsection{Localization}

Let \(\nabla_j\psi(v)=\frac12(\psi(v+e_j)-\psi(v-e_j))\). For \(\nu\in\R^3\) let
\begin{equation}\label{eq:local}
 \ell_r(\nu)=\sum_v\Big[r\nu_1\phi_+\phi_-+\nu_2\big(\phi_+\nabla_1\phi_+-\phi_-\nabla_1\phi_-\big)+\nu_3\big(\phi_+\nabla_2\phi_-+\phi_-\nabla_2\phi_+\big)\Big](v),
\end{equation}
considered as a plane kernel by writing \(\nabla_j\psi(v)=\frac12(\partial_j\psi(v)+\partial_j\psi(v-e_j))\). Then \(\norm{\ell_r(\nu)}_{r}\le C\Gamma^2|\nu|\). A plane kernel is called \emph{invariant} if it is invariant under the maps \(\Theta_1,\Theta_2\) of \eqref{eq:refl}. They act on words, since a reflected forward difference is, up to sign, a forward difference based at a neighbouring site.

\begin{lemma}\label{le:loc}
There is a linear map \(\cD:K\mapsto(\nu,J)\) on invariant plane kernels such that \(K=\ell_r(\nu)+J\) as formal polynomials, \(J\) is invariant and contains no words with \((n,q)\in\{(2,0),(2,1),(4,0)\}\), and
\begin{equation}\label{eq:locbound}
 \norm{\cD K}_r:=\Gamma^2|\nu|+\norm J_{r,\mu}\le C\norm K_{r,\frac32\mu}\qquad(0<r\le1).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Degree two, order zero.} In a word \(\phi_{\omega}(v)\phi_{\omega'}(v')\) write \(\phi_{\omega'}(v')\) as \(\phi_{\omega'}(v)\) plus a sum of forward differences along a shortest path. Replace each \(\partial_j\phi_{\omega'}(v'')\) in this sum by \(\nabla_j\phi_{\omega'}(v)\). The error is
\[
 \tfrac12\big[\partial_j\phi_{\omega'}(v'')-\partial_j\phi_{\omega'}(v)\big]+\tfrac12\big[\partial_j\phi_{\omega'}(v'')-\partial_j\phi_{\omega'}(v-e_j)\big],
\]
and each bracket is a sum of second differences along a path. So
\[
 \phi_\omega(v)\phi_{\omega'}(v')=\phi_\omega(v)\phi_{\omega'}(v)+\sum_{j}(v'-v)_j\,\phi_\omega(v)\nabla_j\phi_{\omega'}(v)+(\text{words of order }2),
\]
with at most \(C(1+D)^2\) words of order two.

\emph{Degree two, order one.} Put the undifferentiated label first and replace the first difference in the other one by \(\nabla_j\) at \(v\), in the same way. This gives at most \(C(1+D)\) words of order two.

\emph{Degree four, order zero.} Two of the four labels have the same species. Write one of these fields as the other plus a sum of at most \(D\) differences along a path in a shortest graph spanning the word. Since \(\phi_\omega(v)^2=0\), only words of order one remain.

All words of other types are left unchanged. The new words have length at most \(D+C\). Finally we average over the group generated by \(\Theta_1,\Theta_2\), that is, we apply the procedure to the images of \(K\) and map the results back. This preserves the identity. Among the local terms \(\phi_\omega\phi_{\omega'}\) only \(\phi_+\phi_-\) is nonzero. Under \(\Theta_1\) the term \(\phi_\omega\nabla_j\phi_{\omega'}\) is multiplied by \(-\omega\omega'\), and by another factor \(-1\) if \(j=1\). So \(j=1\) occurs only with \(\omega=\omega'\) and \(j=2\) only with \(\omega\ne\omega'\). Invariance under \(\Theta_2\), \(\phi_\pm\mapsto i\phi_\mp\), leaves exactly the three combinations in \eqref{eq:local}.

An increase of the order by \(i\le2\) changes the weight by \(r^i\) and produces at most \(C(1+D)^i\) words. The factor \((r(1+D))^i\) is at most \(Ce^{\mu rD/2}\). The same holds for the coefficients: \(r\nu_1\) is a sum of coefficients of weight \(r^{-1}\), and \(\nu_2,\nu_3\) are sums of coefficients of order zero times displacements, or of coefficients of order one.
\end{proof}

The identity in Lemma~\ref{le:loc} does not commute with folding, because a translate may keep some of the words in an identity and lose others. The difference is an edge term.

\begin{lemma}\label{le:edge}
(a) For an invariant plane kernel \(K\) with \(\cD K=(\nu,J)\), the polynomial \(\Pi K-\Pi(\ell_r(\nu)+J)\) is given by an edge kernel \(K'\) with \(\norm{K'}^e_{r,\frac32\mu_e}\le C\norm K_{r,\frac32\mu}\).

(b) For every edge kernel \(K\) there is an edge kernel \(\mathcal R K\) that defines the same polynomial in the physical fields, contains no words with \((n,q)=(2,0)\), and satisfies \(\norm{\mathcal RK}^e_{r,\mu_e}\le C\norm K^e_{r,\frac32\mu_e}\).
\end{lemma}
\begin{proof}
(a) Consider one word \(w\) of \(K\) and the words produced from it by one of the four averaged procedures. All their stencils lie in a common vertical interval of length at most \(D(w)+C\). If a vertical translate of this interval lies in the rows \(1,\dots,M\), the identity holds after folding. If it is disjoint from these rows, nothing is kept. There are at most \(C(1+D(w))\) other translates. For them every word that is kept has \(D_e\le2D(w)+C\), because the interval reaches a wall. As in the proof of Lemma~\ref{le:loc} the change of order costs \(C(r(1+D))^i\). The number of translates costs \(C(1+D)\), and the change from the weight \(r^{-2}\) to \(r^{-1}\) gives a factor \(r\). Since \(3\mu_e(D+C)\le\mu D/10+C\), the claim follows.

(b) Let \(w=(\phi_\omega(v),\phi_{\omega'}(v'))\), and let \(\mathcal G\) be a connected graph of length \(D_e(w)\) in \(\bar\cC\) that contains \(v,v'\) and a site \(v_0\) of row \(0\) or \(M+1\). It is a tree. We lift it to \(\Z\times\{0,\dots,M+1\}\) and write
\[
 \phi_\omega(v)\phi_{\omega'}(v')=\big[\phi_\omega(v)-\phi_\omega(v_0)\big]\phi_{\omega'}(v')+\phi_\omega(v_0)\big[\phi_{\omega'}(v')-\phi_{\omega'}(v_0)\big]+\phi_\omega(v_0)\phi_{\omega'}(v_0).
\]
By \eqref{eq:closure} one of the two species vanishes at \(v_0\), and the square of the other one is zero. So the last term vanishes. The brackets are sums of at most \(D_e(w)\) differences along \(\mathcal G\). The resulting words have order one and do not have larger \(D_e\). The factor \(rD_e\) is at most \(Ce^{\mu_erD_e/2}\). To preserve invariance under horizontal translations we average over all choices of \(\mathcal G\) and \(v_0\).
\end{proof}

\subsection{One scale}

Let \(P_g(\mathrm d\psi)\) be the Grassmann Gaussian integral with covariance \(g\). For an even polynomial \(\cV\) without constant term let
\begin{equation}\label{eq:step}
 \cV'(\phi)=\log\int P_g(\mathrm d\psi)e^{\cV(\phi+\psi)}-\log\int P_g(\mathrm d\psi)e^{\cV(\psi)}=\sum_{s\ge1}\frac1{s!}\,\cE^{\mathsf T}\big(\cV(\phi+\cdot);\dots;\cV(\phi+\cdot)\big)-\mathrm{const},
\end{equation}
where \(\cE^{\mathsf T}\) is the truncated expectation of \(s\) factors. For lists \(C_1,\dots,C_s\) of labels, \(s\ge2\), the Battle--Brydges--Federbush formula \cite{BF,GMR} reads
\begin{equation}\label{eq:BBF}
 \cE^{\mathsf T}(\psi_{C_1};\dots;\psi_{C_s})=\sum_T\pm\prod_{(f,f')\in T}g(f,f')\int P_T(\mathrm d\mathbf t)\,\Pf\big[t_{i(f)i(f')}\,g(f,f')\big] .
\end{equation}
Here \(T\) runs over sets of \(s-1\) pairs of labels that form a tree on the vertices \(1,\dots,s\), the Pfaffian is over the labels not in \(T\), \(i(f)\) is the index of the list containing \(f\), \(P_T\) is a probability measure, and \(t_{ii'}\) is a scalar product of unit vectors \(\mathbf u_i,\mathbf u_{i'}\in\R^s\). For \(s=1\) the expectation is \(\Pf[g(f,f')]\).

We apply \eqref{eq:step} to \(\cV=\Pi U+K\) with \(g=g^{(h)}\), and on the plane to \(U\) with \(g=g^{(h)}_\infty\). In the second case \(\cV'\) is a formal sum of words. We write \(U+\Delta_h(U)\) for its kernel, so \(\Delta_h(U)\) collects all terms with at least one contraction.

\begin{proposition}\label{pr:one}
There are \(\Gamma_0\), \(C\) and \(\varepsilon_0>0\) such that the following holds for \(\Gamma\ge\Gamma_0\). Let \(U\) be an invariant plane kernel and let \(F_h(U)=\cD\Delta_h(U)\) be computed at scale \(r/2\), \(r=2^h\). If \(h\le0\) and \(\norm U_r\le\varepsilon_0\), then
\begin{equation}\label{eq:Fbound}
 \norm{F_h(U)}_{r/2}\le C\Gamma^{-2}\sum_{s\ge1}(C\norm U_r)^s .
\end{equation}
If \(h_*<h\le0\), and \(K\) is an edge kernel with \(\norm U_r+\norm K^e_r\le\varepsilon_0\), then the result \(\cV'\) of the integration \eqref{eq:step} on the cylinder is
\begin{equation}\label{eq:Gdef}
 \cV'=\Pi\big(U+F_h(U)\big)+K+G_h(U,K),\qquad
 \norm{G_h(U,K)}^e_{r/2}\le C\Gamma^{-2}\sum_{s\ge1}\big(C(\norm U_r+\norm K^e_r)\big)^s ,
\end{equation}
where \(G_h(U,K)\) contains no words with \((n,q)=(2,0)\). The bounds are sums of bounds for \(s\)-linear expressions, in which the powers can be replaced by products of the norms of the \(s\) arguments. The integral \(\int P_{g^{(h)}}(\mathrm d\psi)e^{\cV(\psi)}\) is not zero.
\end{proposition}
\begin{proof}
\emph{Step 1. Counting.} Expand each of the \(s\) factors into words \(w_i\) of degree \(n_i\) and choose the set \(C_i\) of contracted labels in \(w_i\). Let \(Q=\sum|C_i|\), \(N=\sum n_i\), let \(q=\sum q(w_i)\), and let \(q_c\) be the number of differences on contracted labels. We exclude the term \(s=1\), \(Q=0\), so \(Q\ge2\). For \(s\ge2\) all \(C_i\) are nonempty, \(Q\ge2(s-1)\), and by Pr\"ufer's code the number of sets \(T\) is at most \(Q^{s-2}\prod_i|C_i|\). Since \(Q^s/s!\le e^Q\) and \(\prod|C_i|\le2^Q\), this number divided by \(s!\) is at most \(C^Q\). We may therefore fix \(T\).

By \eqref{eq:gram}, Hadamard's inequality and tensoring with the vectors \(\mathbf u_i\), the Pfaffian in \eqref{eq:BBF} is at most \(\prod_fCr^{1/2+q(f)}\) over its labels. With \eqref{eq:decay} for the pairs in \(T\) we obtain, for each choice,
\begin{equation}\label{eq:term}
 |\text{term}|\le C^Q\,r^{\frac Q2+q_c}\prod_i|\cV(w_i)|\prod_{\ell\in T}e^{-cr|d_\ell|},
\end{equation}
where \(d_\ell\) is the displacement between the sites of the two labels of \(\ell\).

\emph{Step 2. The plane.} Let \(H=\sum_iD(w_i)+\sum_{\ell\in T}|d_\ell|\). Joining shortest graphs for the \(w_i\) by paths along \(T\) shows that the word formed by the retained labels has \(D\le H\). So \(e^{\frac34\mu rD}\) is bounded by \(\prod_ie^{\frac34\mu rD(w_i)}\) times half of the decay in \eqref{eq:term}. Modulo a common translation the configuration is determined by the words modulo translations and by the \(d_\ell\). Each sum over \(d_\ell\in\Z^2\) costs \(Cr^{-2}\), altogether \(C^Qr^{-2(s-1)}\). In
\[
 \prod_i\Big(\Gamma^{-n_i}r^{2-\frac{n_i}2-q(w_i)}\Big)\cdot r^{\frac Q2+q_c}\cdot r^{-2(s-1)}
 =\Gamma^{-N}r^{2-\frac{N-Q}2-(q-q_c)}
\]
the power of \(r\) is the inverse of the one in \eqref{eq:Pnorm} for the retained word. Replacing \(r\) by \(r/2\) in the output weight gives a factor at most \(4\cdot2^{-(N-Q)/2}\). The \(Q\) contracted labels contribute \(\Gamma^{-Q}\). The sum over the choices of the \(C_i\) is thus at most
\begin{equation}\label{eq:binom}
 4\sum_{Q\ge2}\binom NQ\Big(\frac C\Gamma\Big)^Q2^{-\frac{N-Q}2}\le4\binom N2\Big(\frac C\Gamma\Big)^2\Big(2^{-1/2}+\frac C\Gamma\Big)^{N-2}\le\frac{C'}{\Gamma^2},
\end{equation}
if \(\Gamma\) is large. The constant to the power \(Q\) does not involve the retained labels, and this is essential here. Since \(\frac34\mu r=\frac32\mu\frac r2\), we have shown \(\norm{\Delta_h(U)}_{r/2,\frac32\mu}\le C\Gamma^{-2}\sum_s\norm U_r^s\). Lemma~\ref{le:loc} gives \eqref{eq:Fbound}.

\emph{Step 3. Cylinder terms with an edge input.} Let at least one of the inputs come from \(K\). For inputs from \(\Pi U\) use the length \(D\) of the unfolded word, for those from \(K\) use \(D_e\), and let \(H\) be the sum of these lengths and of the distances \(|d_\ell|_\cC\). The union of the graphs reaches a wall, so the retained word has \(D_e\le H\). Root the tree \(T\) at an edge input. Modulo horizontal translations there is no free sum at the root. For a child from \(\Pi U\), attached by a given label, there is at most one translate in each orbit once the site of this label is given, and the sum over this site costs \(Cr^{-2}\). For a child from \(K\) the row of the label is summed in the norm, and the sum over the horizontal distance costs \(Cr^{-1}\), because \(\sum_xe^{-cr|x|_L}\le C/r\). With \(s_1\) plane and \(s_2\ge1\) edge inputs the powers combine to \(r^{2s_1+s_2-2s_1-(s_2-1)}=r^1\), as required in \eqref{eq:Enorm}. The rest is as in Step 2.

\emph{Step 4. Cylinder terms with plane inputs only.} Let \(\Delta_h^\cC(U)\) be the sum of these terms with at least one contraction. We compare it with \(\Pi\Delta_h(U)\) and claim
\begin{equation}\label{eq:compare}
 \norm{\Delta_h^\cC(U)-\Pi\Delta_h(U)}^e_{\frac r2,\frac32\mu_e}\le C\Gamma^{-2}\sum_{s\ge1}(C\norm U_r)^s .
\end{equation}
Fix the words \(w_i\) modulo translations, the sets \(C_i\) and the tree \(T\), and take one retained label as anchor. Let \(y\in\{1,\dots,M\}\) be its row and \(t(y)=\min(y,M+1-y)\). Modulo horizontal translations, a term of \(\Pi\Delta_h(U)\) is given by \(y\) and the displacements \(d_\ell\in\Z^2\), under the condition that all \emph{retained} stencils lie in the rows \(1,\dots,M\). A term of \(\Delta^\cC_h(U)\) is given by \(y\) and by \(d_\ell\) whose horizontal components run over a fixed set of shortest representatives modulo \(L\), under the condition that \emph{all} stencils lie in these rows. With \(H\) as in Step 2, the retained word has \(D_e\le H+t(y)\) in both cases. We show that the sum over \(y\) costs at most \(C/r\) in addition to the bounds of Step 2. This changes the exponent \(2\) into \(1\), as required.

If \(L<32\), then \(M<32\) and \(r\) is bounded below, and we estimate both sums separately.

If \(H\ge L/8\), we also estimate both sums separately. Now \(t(y)\le M\le L\le8H\), so \(\frac34\mu_erD_e\le\frac{7}{100}\mu rH\). After paying for this weight, there remains a factor \(e^{-\frac12\mu rH}\le e^{-\mu rL/16}\) from the difference of the input weights \(e^{\mu rD(w_i)}\) and the line decay. The number \(M\le L\) of values of \(y\) costs \(Le^{-\mu rL/16}\le C/r\).

Let \(H<L/8\) and \(L\ge32\). Then all \(d_\ell\) occur in both sums. If in a term of \(\Pi\Delta_h(U)\) some stencil leaves the rows \(1,\dots,M\), then \(t(y)\le H+1\). There are at most \(2H+2\) such \(y\), and \((H+1)e^{-\frac12\mu rH}\le C/r\). For all other terms the two sums contain the same input coefficients. We unfold all words along \(T\). Then every horizontal difference between contracted labels is less than \(L/8+8\), the folding signs of contracted labels are contained in the antiperiodic extension of \(g^{(h)}\), and those of retained labels are the same in both sums. Every site has distance at least \(t(y)-H\) from the walls. By Proposition~\ref{pr:diff}, for contracted labels,
\[
 |g^{(h)}(f,f')-g^{(h)}_\infty(f,f')|\le Cr^{1+q(f)+q(f')}e^{-cr(t(y)-H)_+} .
\]
For a line of \(T\) we take the geometric mean of this bound and of \eqref{eq:decay}. The difference of the two Pfaffians, taken at the same \(\mathbf t\), is
\[
 \int_0^1\mathrm d\lambda\sum_{f<f'}\pm\,t_{i(f)i(f')}\big(g^{(h)}-g^{(h)}_\infty\big)(f,f')\,\Pf\big[t\,g_\lambda\big]_{\widehat{f},\widehat{f'}},\qquad g_\lambda=(1-\lambda)g^{(h)}_\infty+\lambda g^{(h)} .
\]
The covariance \(g_\lambda\) has a Gram representation in the direct sum of the two spaces with the bounds \eqref{eq:gram}. There are at most \(Q^2\) pairs. So the difference of the two terms satisfies \eqref{eq:term} with \(c/2\) in place of \(c\) and with the additional factor \(e^{-\frac c2r(t(y)-H)_+}\). Since \(H+t(y)\le2H+(t(y)-H)_+\), the weight \(e^{\frac34\mu_erD_e}\) uses only small fractions of the decay. The sum over \(y\) is at most \(\sum_ye^{-\frac c4r(t(y)-H)_+}\le2H+C/r\), and again \(He^{-\frac12\mu rH}\le C/r\). This proves \eqref{eq:compare}.

\emph{Step 5. Conclusion.} By \eqref{eq:compare} and Step 3, \(\cV'=\Pi U+\Pi\Delta_h(U)+K+K_1\) with an edge kernel \(K_1\) that satisfies the bound in \eqref{eq:Gdef} at rate \(\frac32\mu_e\). By Lemma~\ref{le:edge}(a), \(\Pi\Delta_h(U)=\Pi F_h(U)+K_2\) with the same bound for \(K_2\). Put \(G_h=\mathcal R(K_1+K_2)\).

The algebra on the cylinder is finite. Replace \(\cV\) by \(u\cV\) with a scalar \(u\). For \(|u|\le2\) the series \eqref{eq:step} converges absolutely, if \(\varepsilon_0\) is small. This includes the constant terms, for which one fixes the position of one input at the cost of a factor depending on \(\cC\). For small \(u\) the exponential of the series is \(\int P_g(\mathrm d\psi)e^{u\cV(\phi+\psi)}\), a polynomial in \(\phi\) with coefficients that are entire in \(u\). By analyticity this holds at \(u=1\), and the integral at \(\phi=0\) is the exponential of a convergent series.
\end{proof}

\subsection{The massive step}\label{sec:massive}

By \eqref{eq:Sm} the covariance of \(\xi\) is diagonal in the rows, and up to signs it is the folding of \((-\tau)^{x-x'}\1_{\{x\ge x'\}}\) between \(\xi_-\) and \(\xi_+\). So it is bounded by \(Ce^{-c|v-v'|_\cC}\). It has a Gram representation with bounded vectors, because its symbol \((1+\tau e^{-ik})^{-1}\) is bounded. For horizontal differences below \(L/8+8\) it differs from its plane version by at most \(Ce^{-cL}\le Ce^{-c\,w(v)}\).

We integrate \(\xi\) in \eqref{eq:start}. The input is \(\cV=\Pi\cV_\infty+\cV^e\) of Lemma~\ref{le:input}, without differences, and we measure it in the norms \eqref{eq:Pnorm}, \eqref{eq:Enorm} with \(r=1\), \(\Gamma\) replaced by \(2\Gamma\), and doubled rates. Every retained field then gains a factor \(\frac12\), and the proof of Proposition~\ref{pr:one} applies with \(r=1\). Now all labels \(\xi\) and none of the labels \(\phi\) are contracted. Words without \(\xi\) are transmitted unchanged. Every word that contains \(\xi\) comes from \(W_\cC\), so all terms with contractions are bounded by \(C_\Gamma\kappa^{-1}\). We localize the whole result by Lemmas~\ref{le:loc} and \ref{le:edge}, including the transmitted words. The outcome is the following.

\begin{lemma}\label{le:massive}
Let \(\rho=\kappa^{-1}+|\mathbf x|\). For \(\kappa\ge\kappa_1(\Gamma)\) and \(|\mathbf x|\le x_1(\Gamma)\), the action after the integration of \(\xi\) is \(\Pi U_0+K_0\) with \(U_0=\ell_1(a(\mathbf x))+J_0(\mathbf x)\), where \(J_0\) contains no words with \((n,q)\in\{(2,0),(2,1),(4,0)\}\), \(K_0\) contains no words with \((n,q)=(2,0)\), and
\begin{gather*}
 \Gamma^2|a(\mathbf x)|+\norm{J_0(\mathbf x)}_1+\norm{K_0}^e_1\le C_\Gamma\rho,\qquad \norm{J_0(\mathbf x)_{n\ge4}}_1\le C_\Gamma\kappa^{-1},\\
 |a(\mathbf x)-a_{\mathrm{free}}(\mathbf x)|\le C_\Gamma\kappa^{-1},\qquad
 a_{\mathrm{free}}(\mathbf x)=\Big(\frac{\tau-f(\tau)}{\zeta},\ \frac{\gamma_1(\tau)}\zeta-\gamma_1(z),\ \frac{\tau}{2\zeta}-\frac{f(z)}2\Big),
\end{gather*}
with \(\gamma_1(s)=s/(1+s)^2\) and \(f(s)=(1-s)/(1+s)\). \(a\) and \(J_0\) do not depend on \(L,M\) and are continuous in \(\mathbf x\).
\end{lemma}
\begin{proof}
Only the formula for \(a_{\mathrm{free}}\) remains to be shown. It is the local part of \(\zeta^{-1}S_c^{\tau,\tau}-S_c^{z,f(z)}\). By \eqref{eq:Sc}, the plane version of \(S_c^{t_1,t_2}\) is
\[
 \sum_{v}\Big[-\sum_nb_n\phi_{+,v}\phi_{-,v+ne_1}+t_2\phi_{+,v}\phi_{-,v+e_2}\Big]-\frac1{2}\int\frac{\mathrm dk}{2\pi}\,i\Delta(k)\big[\phi_+(-k)\phi_+(k)-\phi_-(-k)\phi_-(k)\big]
\]
with an even sequence \(b_n\), \(\sum_nb_n=b(0)=f(t_1)\). The first terms contribute \(t_2-f(t_1)\) to \(\nu_1\), nothing to \(\nu_2\), and, after averaging over reflections, \(t_2/2\) to \(\nu_3\). By the Fourier convention, \(\nabla_1\) corresponds to \(-i\sin k\), and \(-\frac i2\Delta(k)=-i\sin k\,(\gamma_1(t_1)+O(k^2))\). So the last terms contribute \(\gamma_1(t_1)\) to \(\nu_2\). For \(t_1=z\), \(t_2=f(z)\) the first component vanishes.
\end{proof}

At \(\mathbf x=0\) one has \(\tau=z=f(z)=z_I\). The derivative \(\mathsf J\) of \(a_{\mathrm{free}}\) at \(\mathbf x=0\) is invertible. Indeed the first component depends to first order only on \(\beta\), with derivative \((1-z_I^2)(1-f'(z_I))>0\), and the determinant of the derivatives of the other two components with respect to \((z,\zeta)\) is \(\frac12\big(z_I\gamma_1'(z_I)-\gamma_1(z_I)f'(z_I)\big)>0\), because \(\gamma_1'>0>f'\) at \(z_I\).

\subsection{Tuning on the plane}

Fix \(0<\theta<1\), and write \(r_h=2^h\). We look for a sequence of invariant plane kernels
\begin{equation}\label{eq:traj}
 U_h=\ell_{r_h}(\nu_h)+J_h,\qquad h\le0,
\end{equation}
with \(J_h\) free of words with \((n,q)\in\{(2,0),(2,1),(4,0)\}\), such that \(U_{h-1}=U_h+F_h(U_h)\) as polynomials. If \(F_h(U_h)=(b_h,J'_h)\), this means
\begin{equation}\label{eq:rec}
 J_{h-1}=J_h+J_h',\qquad \nu_{h-1}=\diag(2,1,1)\nu_h+b_h ,
\end{equation}
since \(r_h\nu_1=r_{h-1}\cdot2\nu_1\).

\begin{proposition}\label{pr:tune}
There is \(\Gamma=\Gamma(\theta)\) and for this \(\Gamma\) there are \(\kappa_1(\theta)\), \(C_\theta\) such that for every \(\kappa\ge\kappa_1(\theta)\) there is \(\mathbf x=\mathbf x(\kappa)\in\R^3\) with \(|\mathbf x|\le C_\theta\kappa^{-1}\) for which the recursion \eqref{eq:rec} with the initial data \(J_0=J_0(\mathbf x)\), \(\nu_0=a(\mathbf x)\) of Lemma~\ref{le:massive} satisfies
\begin{equation}\label{eq:Ubound}
 \norm{U_h}_{r_h}\le C_\theta\,\kappa^{-1}r_h^\theta\qquad\text{for all }h\le0 .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Trajectories with free \(\nu_0\).} Fix \(\mathbf x\). On the space of sequences \((\nu_h,J_h)_{h\le0}\) of this type with finite norm
\[
 X=\sup_{h\le0}r_h^{-\theta}\max\big(\Gamma^2|\nu_h|,\norm{J_h}_{r_h}\big),
\]
which is complete, consider the map
\begin{equation}\label{eq:map}
 \widehat J_0=J_0(\mathbf x),\qquad \widehat J_{h-1}=J_h+J_h',\qquad \widehat\nu_h=-\sum_{i\le h}\diag(2,1,1)^{-(h-i+1)}\,b_i .
\end{equation}
A fixed point satisfies \eqref{eq:rec}, but its \(\nu_0\) is determined by \(J_0(\mathbf x)\). Words in \(J_h\) have \(\frac n2+q-2\ge1\), so \(\norm{J_h}_{r_{h-1}}\le\frac12\norm{J_h}_{r_h}\). By the multilinear form of \eqref{eq:Fbound}, on a ball \(X\le\delta\) with \(\delta\) small the differences of \(b_h\) (times \(\Gamma^2\)) and of \(J_h'\) are at most \(C\Gamma^{-2}r_h^\theta\) times the distance of the two sequences. So the map has Lipschitz constant at most
\[
 \max\Big(2^\theta\big(\tfrac12+C\Gamma^{-2}\big),\ \frac{C\Gamma^{-2}}{1-2^{-\theta}}\Big),
\]
which is less than one for \(\Gamma\ge\Gamma(\theta)\). We fix such a \(\Gamma\), and we also require \(\Gamma\) to be large enough for \eqref{eq:edgeind} and Section~\ref{sec:sources}. The image of zero has norm at most \(C\rho\). So for small \(\rho\) there is a unique fixed point in the ball, and \(X\le C_\theta\rho\). We denote its value of \(\nu_0\) by \(\nu_0(\mathbf x)\).

\emph{A quadratic bound.} We claim
\begin{equation}\label{eq:quad}
 |\nu_0(\mathbf x)|\le C_\theta(\kappa^{-1}+\rho^2).
\end{equation}
In \(F_h(U)\) the part linear in \(U\) contains at least one contraction and has positive degree, so it depends only on words of degree at least four. All other parts are at most \(C\rho^2r_h^\theta\). Let \(Y=\sup_hr_h^{-\theta}\norm{(J_h)_{n\ge4}}_{r_h}\). Then \(Y\le C\kappa^{-1}+2^\theta(\frac12+C\Gamma^{-2})Y+C_\theta\rho^2\), so \(Y\le C_\theta(\kappa^{-1}+\rho^2)\). Inserting this into the last formula of \eqref{eq:map} gives \eqref{eq:quad}.

\emph{Continuity.} \(J_0(\mathbf x)\) is continuous. The covariances \(g_\infty^{(h)}\) are continuous in \(z\) and satisfy \eqref{eq:decay} uniformly. So at each fixed scale \(F_h(U)\) is jointly continuous, by dominated convergence in the convergent sums. Hence the iterates of \eqref{eq:map} starting from zero are continuous at each scale, the sums over \(i\) converging uniformly. They converge uniformly in \(\mathbf x\), and \(\nu_0(\mathbf x)\) is continuous.

\emph{Matching.} We need \(a(\mathbf x)=\nu_0(\mathbf x)\). Consider the continuous map
\[
 \mathbf x\longmapsto-\mathsf J^{-1}\big[a(\mathbf x)-\mathsf J\mathbf x-\nu_0(\mathbf x)\big].
\]
By Lemma~\ref{le:massive} and \eqref{eq:quad} its norm is at most \(C_\theta(\kappa^{-1}+|\mathbf x|^2)\). For suitable \(K\) and large \(\kappa\) it maps the ball of radius \(K\kappa^{-1}\) into itself. By Brouwer's theorem it has a fixed point, for which \(a(\mathbf x)=\nu_0(\mathbf x)\). At this point \(\rho\le C_\theta\kappa^{-1}\), which gives \eqref{eq:Ubound}.
\end{proof}

From now on \(\theta\), \(\Gamma=\Gamma(\theta)\) and \(\mathbf x=\mathbf x(\kappa)\) are fixed as in Proposition~\ref{pr:tune}. We write \(\beta_*=\beta_*(\kappa)\), \(z\) and \(\zeta\) for the corresponding parameters. They do not depend on \(L\) and \(M\), and
\begin{equation}\label{eq:params}
 |\beta_*-\beta_I|+|z-z_I|+|\zeta-1|\le C_\theta\kappa^{-1} .
\end{equation}

\subsection{The cylinder}

\begin{theorem}\label{th:flow}
Let \(\beta=\beta_*\). For all even \(L\ge M\ge2\) and \(h_*\le h\le0\), the action on \(\cC_{L,M}\) before the integration of the scale \(h\) is \(\cV_h=\Pi U_h+K_h\), where \(K_h\) contains no words with \((n,q)=(2,0)\) and
\begin{equation}\label{eq:S-est}
 \varepsilon_h:=\norm{U_h}_{r_h}+\norm{K_h}^e_{r_h}\le C_\theta\,\kappa^{-1}r_h^\theta .
\end{equation}
The normalizing integrals of all scales \(h>h_*\) do not vanish.
\end{theorem}
\begin{proof}
For \(h=0\) this is Lemma~\ref{le:massive}. For \(h_*<h\le0\) put \(K_{h-1}=K_h+G_h(U_h,K_h)\). By \eqref{eq:Gdef} and the recursion for \(U_h\) this is the exact action. Words in \(K_h\) have \(\frac n2+q-1\ge1\), so \(\norm{K_h}^e_{r_{h-1}}\le\frac12\norm{K_h}^e_{r_h}\), and with \(e_h=\norm{K_h}_{r_h}^e\)
\begin{equation}\label{eq:edgeind}
 e_{h-1}\le\tfrac12e_h+C\Gamma^{-2}\big(\norm{U_h}_{r_h}+e_h\big),\qquad 2^\theta\big(\tfrac12+C\Gamma^{-2}\big)<1,
\end{equation}
as long as \(\norm{U_h}_{r_h}+e_h\) is small. Dividing by \(r_{h-1}^\theta\) and using \eqref{eq:Ubound} we obtain \(e_h\le C_\theta\kappa^{-1}r_h^\theta\) by induction, and for large \(\kappa\) the smallness condition persists.
\end{proof}

The estimate \eqref{eq:diff} is used only for \(h>h_*\). The scale \(h_*\) is integrated in the next section together with the marked spins.

\section{Marked spins}\label{sec:sources}

We now include the insertions in \eqref{eq:start}, at \(\beta=\beta_*\) and on a cylinder \(\cC=\cC_{L,M}\). Let \(A=\{y_1,\dots,y_m\}\) be a set of wall sites, listed from right to left. By horizontal translation we may assume that the seam is far from \(A\). Introduce Grassmann variables \(\eta_1,\dots,\eta_m\), and add \(\zeta^{-1/2}\sum_i\phi_{-,y_i}\eta_i\) to the exponent in the numerator of \eqref{eq:start}.

\subsection{The coefficients}

After the integration of all scales larger than \(r=2^h\), the exponent consists of \(\cV_h\) from Theorem~\ref{th:flow}, of terms that contain at least one \(\eta_i\) and at least one field \(\phi\), and of terms that contain only \(\eta\)'s. For a nonempty \(S\subset A\) let \(B_h(S)\) be the coefficient of \(\prod_{y_i\in S}\eta_i\) (in a fixed order) in the terms of the second kind, a polynomial \(\sum_wB_h(S;w)\phi_w\) of positive degree \(n\equiv|S|\) modulo \(2\). Let \(\mathfrak t_h(S)\) be the coefficient of \(\prod_{y_i\in S}\eta_i\) in the terms without \(\phi\) that are produced by the integration of the scale \(h\), and put
\begin{equation}\label{eq:tS}
 \mathfrak t(S)=\sum_{h_*\le h\le0}\mathfrak t_h(S) .
\end{equation}
The massive field does not occur in the insertions, and the terms with \(\eta\) are not localized. So \(B_0(\{y\})=\zeta^{-1/2}\phi_{-,y}\) and \(B_0(S)=0\) for \(|S|\ge2\). The \(\mathfrak t(S)\) are the coefficients of the logarithm of the generating function of the moments. With a suitable choice of signs, for even \(m\),
\begin{equation}\label{eq:partition}
 G_\cC(A):=\Big\langle\prod_{i=1}^m\phi_{y_i}\Big\rangle_\cC=\sum_{\pi}\sgn(\pi)\prod_{S\in\pi}\mathfrak t(S),
\end{equation}
where \(\pi\) runs over the partitions of \(A\) into sets of even size and \(\sgn(\pi)\) is the sign of the permutation that lists the blocks one after the other, each in the order from right to left. For \(m=4\),
\[
 G_\cC(A)=\mathfrak t(A)+\mathfrak t_{12}\mathfrak t_{34}-\mathfrak t_{13}\mathfrak t_{24}+\mathfrak t_{14}\mathfrak t_{23}.
\]

For a word \(w\) and a set \(S\) let \(\delta(w,S)\) be the smallest number of edges of a connected subgraph of \(\bar\cC\) that contains \(S\) and the stencils of \(w\), and let \(\delta(S)\) be the same without \(w\). Put
\begin{equation}\label{eq:X}
 \cX_h(S)=\sum_w|B_h(S;w)|\,\Gamma^nr^{\frac n2+q(w)}e^{\mu_er\delta(w,S)} .
\end{equation}
There is no sum over translations to be divided out, because the sites of \(S\) are fixed. Let
\[
 \varrho=2^{-1/2}+C/\Gamma,
\]
with a constant \(C\) from the next proof. For \(\Gamma\) large, \(\varrho<1\).

\begin{lemma}\label{le:source}
For \(h_*\le h\le0\) and nonempty \(S\),
\begin{equation}\label{eq:source}
 \cX_{h-1}(S)+e^{\frac12\mu_er\delta(S)}|\mathfrak t_h(S)|\le\sum_{k\ge0}\sum_{\ell\ge1}\binom{k+\ell}\ell\varrho^{\ell}\,\varepsilon_h^k\sum_{(S_1,\dots,S_\ell)}\prod_{i=1}^\ell\cX_h(S_i),
\end{equation}
where the last sum runs over ordered partitions of \(S\) into \(\ell\) nonempty sets, and where the term \(\cX_{h-1}(S)\) is omitted if \(h=h_*\). A term on the right in which the input words have total degree \(N\) carries \(\varrho^N\) in place of \(\varrho^\ell\). A term in which a single input \(B_h(S)\) of degree \(n\) and order \(q\) is transmitted without contraction carries \(2^{-n/2-q}\).
\end{lemma}
\begin{proof}
We use \eqref{eq:step} and \eqref{eq:BBF} with \(s=k+\ell\) inputs, \(k\) of them from \(\cV_h\) and \(\ell\ge1\) from the \(B_h(S_i)\). There are \(\binom{k+\ell}\ell\) ways to choose the positions of the latter. As in Step 1 of the proof of Proposition~\ref{pr:one}, the number of trees divided by \(s!\) is at most \(C^Q\), and each term is bounded by \eqref{eq:term}. At \(h=h_*\) this uses Proposition~\ref{pr:decay} at the last scale. Root the tree at an input \(B_h(S_1)\). The graphs for the inputs and the paths along the tree together connect the retained stencils and \(S\). So their total length \(H\) satisfies \(H\ge\delta(w,S)\) and \(H\ge\delta(S)\), and the weights \(e^{\mu_erD}\), \(e^{\mu_erD_e}\), \(e^{\mu_er\delta(w_i,S_i)}\) of the inputs, together with half of the decay along the tree, dominate \(e^{\frac12\mu_er\delta(w,S)}\), and also \(e^{\frac12\mu_er\delta(S)}\).

Now sum over the positions. An input from \(\Pi U_h\) costs \(Cr^{-2}\) and one from \(K_h\) costs \(Cr^{-1}\), which is compensated by the exponents in \eqref{eq:Pnorm} and \eqref{eq:Enorm}. These bounds hold on every cylinder, also if \(rL\) is large. For a further input \(B_h(S_i)\) we ignore the decay of the line leading to it and sum over all its words. The constants are bounded by \(C^Q\), because \(s-1\le Q/2\). The powers of \(r\) on contracted labels cancel. A retained label \(f\) has the weight \((r/2)^{1/2+q(f)}\) in place of \(r^{1/2+q(f)}\). So the sum over the choices of contracted labels is at most \(\prod_f(2^{-1/2-q(f)}+C/\Gamma)\le\varrho^N\), and \(N\ge\ell\). Terms with and without retained labels correspond to different choices, so one bound covers the sum on the left of \eqref{eq:source}.
\end{proof}

The series \eqref{eq:step} with the terms containing \(\eta\) is exact on the cylinder, by the argument at the end of the proof of Proposition~\ref{pr:one}, since only finitely many \(\eta\)'s occur. In particular no normalizing integral vanishes, also at \(h=h_*\).

By Theorem~\ref{th:flow}, \(\varepsilon_h\le\varepsilon:=C_\theta\kappa^{-1}\). For \(\kappa\) large,
\begin{equation}\label{eq:qdef}
 \mathsf q:=\frac{\varrho}{(1-\varepsilon)^2}<1 .
\end{equation}
Since \(\sum_k\binom{k+\ell}\ell\varepsilon^k=(1-\varepsilon)^{-\ell-1}\), the terms with \(\ell=1\) in \eqref{eq:source} are at most \(\mathsf q\,\cX_h(S)\).

\begin{lemma}\label{le:geom}
For every \(S\) there is \(C_S\), depending only on \(|S|\) and \(\theta\), such that \(\cX_h(S)+|\mathfrak t_h(S)|\le C_S\,\mathsf q^{|h|}\) for \(h_*\le h\le0\), uniformly in \(L\ge M\).
\end{lemma}
\begin{proof}
For \(|S|=1\) one has \(\cX_0=\Gamma\zeta^{-1/2}\) and \(\cX_{h-1}\le\mathsf q\cX_h\). For \(|S|\ge2\), \(\cX_0(S)=0\). By induction the terms with \(\ell\ge2\) are at most \(C\mathsf q^{2|h|}\), so \(\cX_{h-1}(S)\le\mathsf q\cX_h(S)+C\mathsf q^{2|h|}\), and iteration gives the claim for \(\cX_h\). Then \eqref{eq:source} gives it for \(\mathfrak t_h\).
\end{proof}

\subsection{A common limit of the cylinders}

\begin{proposition}\label{pr:limit}
For every finite set \(A\) of wall sites, \(G_{\cC_{L,M}}(A)\) converges to a limit \(G_*(A)\) as \(M\to\infty\), along all even \(L\ge M\).
\end{proposition}
\begin{proof}
By \eqref{eq:partition}, by Lemma~\ref{le:geom} and because \(\sum_{h\le-J}\mathsf q^{|h|}\) is small for large \(J\), it suffices to prove convergence of \(\mathfrak t_h(S)\) for each fixed \(h\) and \(S\).

Every polynomial in the fields on \(\bar\cC\) has unique coefficients with respect to the monomials in the physical fields \(\phi_{\pm,(x,j)}\), \(1\le j\le M\), obtained by writing out the differences and inserting \eqref{eq:closurex}. We call them physical coefficients. Each label moves by a bounded distance and produces a bounded number of terms. We prove by induction in \(h\), downwards from \(h=0\), that the physical coefficient of each fixed monomial in \(\cV_h\) and in \(B_h(S)\) converges, where sites are measured from \(S\).

Consider first \(\cV_0\). By Lemma~\ref{le:input} the coefficients of \(\cV\) converge. In the massive step the total degree \(N\) of the inputs and their total length have exponentially small tails, uniformly in \(L\ge M\), if one label of the result is fixed: the bounds of Section~\ref{sec:massive} hold with a slightly larger \(\Gamma\) and slightly larger rates, and the choice of the label costs a factor \(N\). For bounded degree and all sites in a bounded region the finitely many terms converge, because the covariance of \(\xi\) does. The localization does not change physical coefficients.

Now let the claim hold at a scale \(h\), and let \(M\) be so large that \(h>h_*\). By Lemma~\ref{le:source} the contributions to \(\mathfrak t_h(S)\) and to a fixed coefficient of \(B_{h-1}(S)\) from inputs of total degree at least \(N\) are at most \(C_{h}\varrho^{N/2}\), uniformly in the volume. The same holds for a fixed coefficient of \(\cV_{h-1}\), if we root the tree at a retained label near the given monomial and use \(\varrho^N\) as in \eqref{eq:binom}. There are finitely many choices for the number of inputs and their degrees below \(N\). For each of them the expectation in \eqref{eq:step} is a multilinear function of the homogeneous parts of the inputs, and we may evaluate it with physical coefficients. For bounded degree these satisfy, at fixed \(h\), the weighted bounds with an additional constant. So the contribution of terms in which some site has distance at least \(R\) from \(S\), or from the given monomial, is at most \(C_{h,N}e^{-cr R}\). The remaining finitely many terms converge by the induction hypothesis and Lemma~\ref{le:conv}. Letting first \(L\ge M\to\infty\), then \(R\to\infty\) and \(N\to\infty\), we obtain the claim at the scale \(h-1\) and the convergence of \(\mathfrak t_h(S)\).
\end{proof}

This argument compares exact coefficients and not the individual terms of the expansions on different cylinders.

\subsection{One marked spin}

From here on all bounds are uniform in even \(L\ge M\ge2\). Let \(S=\{y\}\), \(y=(x,1)\). The degree \(n\) is odd. We use Lemma~\ref{le:source} with \(\ell=1\). We take \(\Gamma=\Gamma(\theta)\) so large that
\begin{equation}\label{eq:rho3}
 \varrho^3<2^{-\frac12-\theta},
\end{equation}
which is possible since \(\theta<1\). A word of degree one is transmitted with the factor \(2^{-1/2-q}\) if \(k=0\), and words of degree at least three carry at most \(\varrho^3\). Terms with \(k\ge1\) are at most \(C\varepsilon_h\cX_h\). Hence \(\cX_{h-1}(\{y\})\le(2^{-1/2}+C\varepsilon_h)\cX_h(\{y\})\), and since \(\sum_h\varepsilon_h\) is bounded,
\begin{equation}\label{eq:Xone}
 \cX_h(\{y\})\le C\sqrt r .
\end{equation}

Separate the words of degree one without differences,
\[
 B_h(\{y\})=\sum_{\omega,v}l_h(\omega,v;y)\,\phi_{\omega,v}+B_h'(\{y\}),
\]
and let \(\cX_h'\) be the part of \eqref{eq:X} from \(B_h'\). Without an input from \(\cV_h\), the first part reproduces itself and nothing else. So \(\cX'_{h-1}\le\max(\varrho^3,2^{-3/2})\cX'_h+C\varepsilon_h\cX_h\), and \(\cX_0'=0\). With \eqref{eq:rho3} we get
\begin{equation}\label{eq:Xprime}
 \cX_h'\le C_\theta\,\kappa^{-1}r^{\frac12+\theta}.
\end{equation}
The difference \(l_{h-1}-l_h\) comes from \(B_h'\) or from terms with \(k\ge1\). Its weight in \(\cX_{h-1}\) is \(\Gamma(r/2)^{1/2}e^{\frac12\mu_erd(v,y)}\), where \(d(v,y)=|v-y|_\cC\). Dividing by \(\Gamma(r/2)^{1/2}\) we find
\begin{equation}\label{eq:lincr}
 \sum_{\omega,v}e^{\frac12\mu_erd(v,y)}\,|l_{h-1}-l_h|(\omega,v;y)\le C_\theta\,\kappa^{-1}r^\theta .
\end{equation}
In particular \(\sum_{\omega,v}|l_h|\le C\). For \(\mu'=\mu_e/8\), summing over the scales above \(r\) and using \((1+d)e^{\mu'rd}\le Cr_i^{-1}e^{\frac12\mu_er_id}\) for \(r_i\ge r\), we get
\begin{equation}\label{eq:lweighted}
 \sum_{\omega,v}e^{\mu'rd(v,y)}\big(1+d(v,y)\big)|l_h-l_0|(\omega,v;y)\le C_\theta\,\kappa^{-1}r^{\theta-1},\qquad l_0(\omega,v;y)=\zeta^{-1/2}\1_{\{\omega=-,\,v=y\}} .
\end{equation}

Choose for each site \(v\) the lift \(\tilde v\) whose horizontal coordinate lies in \((x-L/2,x+L/2]\), take \(l_h(\omega,\tilde v;y)\) to be the coefficient of the antiperiodically extended field at \(\tilde v\), and put
\begin{equation}\label{eq:zh}
 \mathfrak z_h=\sum_vl_h(-,\tilde v;y),\qquad \mathfrak z=\mathfrak z_{L,M}=\mathfrak z_{h_*} .
\end{equation}
By translation invariance \(\mathfrak z_h\) does not depend on \(y\). It is real, and by \eqref{eq:lincr} and \eqref{eq:params}
\begin{equation}\label{eq:zbound}
 |\mathfrak z_h-\mathfrak z|\le C_\theta\,\kappa^{-1}r^\theta,\qquad |\mathfrak z-1|\le C_\theta\,\kappa^{-1} .
\end{equation}

\begin{lemma}\label{le:pair}
Let \(y,y'\) be wall sites at distance \(d=|y-y'|_\cC\), \(y\) to the right of \(y'\). The contribution to \(\mathfrak t_h(\{y,y'\})\) of the terms with two inputs, both words of degree one without differences, and no input from \(\cV_h\) is
\[
 \mathfrak z^2g^{(h)}_{--}(y,y')+O\big(C_\theta\,\kappa^{-1}r^{1+\theta}e^{-c'rd}\big),\qquad c'=c'(\mu_e)>0 .
\]
\end{lemma}
\begin{proof}
With the signs as in \eqref{eq:partition}, this contribution is
\[
 \sum_{\omega,v}\sum_{\omega',v'}l_h(\omega,\tilde v;y)\,l_h(\omega',\tilde v';y')\,g^{(h)}_{\omega\omega'}(\tilde v,\tilde v') .
\]
In the first argument of \(g^{(h)}\) replace \(\phi_{-,\tilde v}\) by \(\phi_{-,y}\), and \(\phi_{+,\tilde v}\) by the value of \(\phi_+\) in row \(0\) below \(\tilde v\), which is zero. The error is a sum of at most \(1+d(v,y)\) first differences at sites with distance at most \(1+d(v,y)\) from \(y\), and it vanishes for \(l_0\). By \eqref{eq:decay} each difference is at most \(Cr^2e^{-cr|\cdot-\tilde v'|_\cC}\). By \eqref{eq:lweighted}, the total error is at most \(C_\theta\kappa^{-1}r^{\theta-1}\cdot r^2e^{-c'rd}\), where a part of the weights and the triangle inequality yield the decay in \(d\). Do the same in the second argument. This gives \(\mathfrak z_h^2g^{(h)}_{--}(y,y')\) with an error as claimed. By \eqref{eq:zbound} and \(|g^{(h)}|\le Cre^{-crd}\) we may replace \(\mathfrak z_h\) by \(\mathfrak z\).
\end{proof}

\subsection{Several marked spins}

Let \(A\) be as before with minimal spacing \(d\), and let \(L\) be at least twice the distance between the first and the last site of \(A\). For \(S\subset A\), \(|S|=2\), let \(\widehat{\mathfrak t}_h(S)\) be \(\mathfrak t_h(S)\) without the contribution in Lemma~\ref{le:pair}, and for \(|S|>2\) let \(\widehat{\mathfrak t}_h(S)=\mathfrak t_h(S)\). Put
\begin{equation}\label{eq:Dfrak}
 \mathfrak D(S)=\sum_{h_*<h\le0}\cX_{h-1}(S)+\sum_{h_*\le h\le0}|\widehat{\mathfrak t}_h(S)| .
\end{equation}

\begin{proposition}\label{pr:several}
For \(S\subset A\) with \(j=|S|\ge2\), \(\mathfrak D(S)\le j!\,C_\theta^j\,\kappa^{-1}d^{-j/2-\theta}\).
\end{proposition}
\begin{proof}
We sum \eqref{eq:source} over \(h\). Since \(\cX_0(S)=0\), the terms with \(\ell=1\) contribute at most \(\mathsf q\,\mathfrak D(S)\), which is finite and can be absorbed on the left. In the terms with \(\ell\ge2\) we use that the total length \(H\) in the proof of Lemma~\ref{le:source} dominates both \(\delta(w,S)\) and \(\delta(S)\). Hence \(e^{\mu_erH}\ge e^{\frac12\mu_er\delta(w,S)}e^{\frac12\mu_er\delta(S)}\), and these terms carry an additional factor \(e^{-\frac12\mu_er\delta(S)}\). On the cylinder \(\delta(S)\ge(j-1)d\): the projection of a connected graph containing \(S\) to the circle covers all but at most one of the arcs between neighbouring sites of \(S\). If it omits an arc between two sites that are consecutive in the order along \(\Z\), its length is at least \(L/2\), which is at least the distance from the first to the last site.

\emph{All blocks are single sites.} Then \(\ell=j\). If \(k=0\) and all inputs are words of degree one without differences, a connected term requires \(2(j-1)\le j\) contracted labels, so \(j=2\), and this is the contribution removed in \(\widehat{\mathfrak t}_h\). In all other terms either \(k\ge1\) or at least one input is in \(B_h'\). By \eqref{eq:Xone}, \eqref{eq:Xprime}, \eqref{eq:S-est} they contribute at most
\[
 j!\,C^j\kappa^{-1}\sum_{r}r^{\frac j2+\theta}e^{-\frac12\mu_er(j-1)d}\le j!\,C_\theta^j\,\kappa^{-1}d^{-\frac j2-\theta} .
\]
For the last step note that \(\max_xx^{j/2+\theta}e^{-\frac14\mu_e(j-1)x}\le C_\theta^j\), use this for \(x=rd\ge1\) and sum the rest of the exponential, and sum powers of \(r\) for \(rd<1\).

\emph{Some block has at least two sites.} Let \(i<j\) be the number of blocks with a single site. By \eqref{eq:Xone} and since \(i\le j-1\), the corresponding factors together with the additional exponential are at most \((C\sqrt r)^ie^{-\frac12\mu_er(j-1)d}\le C^jd^{-i/2}\). In detail, \((C\sqrt r)^ie^{-\frac12\mu_erid}\le C^id^{-i/2}\). For the other blocks, \(\sum_h\prod\cX_h(S_a)\le\prod\sum_h\cX_h(S_a)\le\prod\mathfrak D(S_a)\). So these terms contribute at most
\[
 \sum_{\ell\ge2}C^\ell\sum_{(S_1,\dots,S_\ell)}d^{-i/2}\prod_{a:|S_a|\ge2}\mathfrak D(S_a) .
\]

\emph{Recursion.} Suppose \(\mathfrak D(S_a)\le|S_a|!\,F_{|S_a|}\kappa^{-1}d^{-|S_a|/2-\theta}\) for all smaller sets. Since \(\kappa^{-1}d^{-\theta}\le1\), one factor \(\kappa^{-1}d^{-\theta}\) can be kept and the others dropped. There are \(j!/\prod_aj_a!\) ordered partitions with block sizes \(j_1,\dots,j_\ell\). So the bound holds for \(S\) with
\[
 F_j=K^j+\sum_{\ell\ge2}K^\ell\sum_{j_1+\dots+j_\ell=j}\ \prod_{a:j_a\ge2}F_{j_a},\qquad K=K_\theta .
\]
The generating function \(F(s)=\sum_{j\ge2}F_js^j\) solves \(F=\sum_{j\ge2}(Ks)^j+\sum_{\ell\ge2}K^\ell(s+F)^\ell\). The right side is analytic in \((s,F)\) near \((0,0)\), and its derivative in \(F\) vanishes there. By the implicit function theorem \(F\) is analytic near zero, so \(F_j\le C_\theta^j\).
\end{proof}

\begin{proposition}\label{pr:pfaff}
Let \(g_{ij}=g_{--}(y_i,y_j)\) be the wall covariance \eqref{eq:FM} on \(\cC_{L,M}\). For all even \(L\ge M\ge2\) with \(L\ge2(x_1-x_m)\) and all even \(m\ge2\),
\begin{equation}\label{eq:finitepf}
 \Big|G_{\cC_{L,M}}(A)-\mathfrak z_{L,M}^m\Pf[g_{ij}]_{i<j}\Big|\le m!\,C_\theta^m\,\kappa^{-1}d^{-\frac m2-\theta} .
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{le:pair} and Proposition~\ref{pr:several}, \(\mathfrak t(\{y_i,y_j\})=\mathfrak z^2g_{ij}+R_{ij}\), where
\[
 |R_{ij}|\le C_\theta\kappa^{-1}\sum_rr^{1+\theta}e^{-c'rd}+\mathfrak D(\{y_i,y_j\})\le C_\theta\kappa^{-1}d^{-1-\theta},
\]
and \(|\mathfrak t(S)|\le|S|!\,C_\theta^{|S|}\kappa^{-1}d^{-|S|/2-\theta}\) for \(|S|\ge4\). Also \(|\mathfrak z^2g_{ij}|\le C\sum_rre^{-crd}\le C/d\). Insert this into \eqref{eq:partition}. The partitions into pairs with all factors \(\mathfrak z^2g_{ij}\) sum to \(\mathfrak z^m\Pf[g_{ij}]\). In every other product there is at least one factor of the type of an error, and further factors \(\kappa^{-1}d^{-\theta}\) may be dropped. The number of partitions with given block sizes is at most \(m!/\prod_aj_a!\), there are at most \(2^m\) compositions of \(m\), and at most \(2^m\) choices of the pairs in which the error is taken. This gives \eqref{eq:finitepf}.
\end{proof}

\begin{corollary}\label{co:limitpf}
There is a real number \(Z_\sigma\) with \(|Z_\sigma-1|\le C_\theta\kappa^{-1}\) such that the limits \(G_*(A)\) of Proposition~\ref{pr:limit} satisfy
\[
 \Big|G_*(A)-Z_\sigma^m\Pf\big[I_z(|x_i-x_j|)\big]_{i<j}\Big|\le m!\,C_\theta^m\,\kappa^{-1}d^{-\frac m2-\theta}
\]
for all even \(m\ge2\) and all \(A\). In particular \(cn^{-1}\le G_*(\{y,y+ne_1\})\le Cn^{-1}\) for large \(n\).
\end{corollary}
\begin{proof}
The numbers \(\mathfrak z_{L,M}\) lie in a compact interval and do not depend on \(A\). Choose a sequence of cylinders with \(L\ge M\to\infty\) along which they converge, and let \(Z_\sigma\) be the limit. Then \(G_{\cC_{L,M}}(A)\to G_*(A)\) by Proposition~\ref{pr:limit} and \(g_{ij}\to I_z(|x_i-x_j|)\) by Lemma~\ref{le:wall}, for every \(A\). The last claim follows from the case \(m=2\) and Lemma~\ref{le:wall}.
\end{proof}

\section{The free state}\label{sec:free}

\begin{proposition}\label{pr:free}
For \(\beta=\beta_*\) and every finite set \(A\) of wall sites, the limit \(G_*(A)\) of Proposition~\ref{pr:limit} equals \(G(A)=\ang{\prod_{y\in A}\phi_y}_\HH\).
\end{proposition}
\begin{proof}
Fix \(M\). A configuration on \(\cC_{L,M}\) or on the rectangle \(R_{n,M}=\{-n,\dots,n\}\times\{1,\dots,M\}\) is a sequence of columns \(\varphi\in\R^M\). With
\[
 \mathsf w(\varphi)=\exp\Big(-\kappa\sum_{j=1}^M(\varphi_j^2-1)^2+\beta\sum_{j=1}^{M-1}\varphi_j\varphi_{j+1}\Big),\qquad
 \mathsf T(\varphi,\varphi')=\mathsf w(\varphi)^{1/2}e^{\beta\varphi\cdot\varphi'}\mathsf w(\varphi')^{1/2},
\]
\(\mathsf T\) is a symmetric Hilbert--Schmidt operator on \(L^2(\R^M)\) with strictly positive kernel, because of the quartic decay of \(\mathsf w\). By Jentzsch's theorem its largest eigenvalue \(\Lambda_0\) is simple, larger than the modulus of every other eigenvalue, and has a strictly positive eigenvector \(\Omega\), \(\norm\Omega=1\). Let \(x_m<\dots<x_1\) be the columns of \(A\), and let \(\mathsf m\) be the multiplication by \(\varphi_1\). The operator
\[
 \mathsf F=\mathsf T\,\mathsf m\,\mathsf T^{x_{m-1}-x_m}\mathsf m\cdots\mathsf T^{x_1-x_2}\,\mathsf m\,\mathsf T
\]
is Hilbert--Schmidt, again by the decay of \(\mathsf w\). Put \(b=x_1-x_m+2\). Then
\[
 G_{\cC_{L,M}}(A)=\frac{\Tr(\mathsf T^{L-b}\mathsf F)}{\Tr\mathsf T^L},\qquad
 \Big\langle\prod_{y\in A}\phi_y\Big\rangle_{R_{n,M}}=\frac{\ang{\mathsf w^{1/2},\mathsf T^{b_1}\mathsf F\,\mathsf T^{b_2}\mathsf w^{1/2}}}{\ang{\mathsf w^{1/2},\mathsf T^{2n}\mathsf w^{1/2}}},\qquad b_1+b+b_2=2n,
\]
with \(b_1,b_2\to\infty\) as \(n\to\infty\). Since \(\Lambda_0^{-n}\mathsf T^n\) tends to the projection onto \(\Omega\) in trace norm and \(\ang{\mathsf w^{1/2},\Omega}>0\), both quotients tend to \(\Lambda_0^{-b}\ang{\Omega,\mathsf F\Omega}\), the first one as \(L\to\infty\) and the second one as \(n\to\infty\).

By Proposition~\ref{pr:limit}, \(G_*(A)=\lim_{M\to\infty}\lim_{L\to\infty}G_{\cC_{L,M}}(A)\), and we have just shown that this is \(\lim_{M\to\infty}\lim_{n\to\infty}\ang{\prod_{y\in A}\phi_y}_{R_{n,M}}\). By Griffiths' inequalities the correlations on \(R_{n,M}\) increase with \(n\) and \(M\). So the iterated limit is their supremum, which is \(G(A)\).
\end{proof}

This step needs cylinders with \(L/M\to\infty\). It is the reason for proving all estimates uniformly in \(L\ge M\).

\section{Identification of the critical point}\label{sec:crit}

By Corollary~\ref{co:limitpf} and Proposition~\ref{pr:free}, at \(\beta=\beta_*\) the free state of the half-plane satisfies
\begin{equation}\label{eq:onen}
 \frac cn\le\ang{\phi_y\phi_{y+ne_1}}_\HH\le\frac Cn\qquad\text{for large }n .
\end{equation}
We show that \eqref{eq:onen} is impossible for \(\beta\ne\beta_c(\kappa)\).

\subsection{Below the critical point}

Suppose \(\beta_*<\beta_c(\kappa)\). By Griffiths' inequalities, \(\ang{\phi_y\phi_{y'}}_\HH\le\ang{\phi_y\phi_{y'}}_{\Z^2}\), where the right side is the correlation in the limit of free boxes in the plane. The susceptibility \(\sum_x\ang{\phi_0\phi_x}_{\Z^2}\) is finite for \(\beta<\beta_c(\kappa)\), by \cite{ABF}, see \cite[Appendix~C]{GPPS22}. This contradicts the lower bound in \eqref{eq:onen}, since \(\sum_n1/n=\infty\).

\subsection{The random cluster representation}

For a finite subgraph \(\Lambda\) of \(\Z^2\) with edge set \(E(\Lambda)\) let \(\Psi_\Lambda\) be the probability measure on \((\omega,a)\in\{0,1\}^{E(\Lambda)}\times(0,\infty)^\Lambda\) given by
\begin{equation}\label{eq:Psi}
 \Psi_\Lambda(\omega,\mathrm da)\propto2^{k(\omega)}\prod_{e=vv'}e^{\beta a_va_{v'}}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\prod_{v}e^{-\kappa(a_v^2-1)^2}\mathrm da_v,\qquad p_e=1-e^{-2\beta a_va_{v'}},
\end{equation}
where \(k(\omega)\) is the number of connected components of the graph of open edges, those with \(\omega_e=1\). Edges outside \(E(\Lambda)\) are considered closed. This is the free \(\phi^4\) random cluster measure of \cite{GPPS25}.

\begin{lemma}\label{le:fk}
\begin{enumerate}
\item[(a)] \(\ang{\phi_v\phi_{v'}}_\Lambda=\Psi_\Lambda[a_va_{v'}\1\{v\leftrightarrow v'\}]\).
\item[(b)] Increasing square integrable functions of \((\omega,a)\) are positively correlated under \(\Psi_\Lambda\).
\item[(c)] If \(\Lambda'\subset\Lambda\), then \(\Psi_{\Lambda'}[F]\le\Psi_\Lambda[F]\) for every bounded increasing function \(F\) of the edges and amplitudes of \(\Lambda'\).
\end{enumerate}
\end{lemma}
\begin{proof}
These facts are contained in \cite[Section~4]{GPPS25}. We recall the arguments. Write \(e^{\beta a_va_{v'}\sigma_v\sigma_{v'}}=e^{\beta a_va_{v'}}[(1-p_e)+p_e\1\{\sigma_v=\sigma_{v'}\}]\) and expand. This gives (a), since conditionally on \((\omega,a)\) the signs are constant on the components and independent for different components. Given \(a\), the law of \(\omega\) is the random cluster measure with \(q=2\) and edge parameters \(p_e\). It has positive correlations and increases with the \(p_e\) \cite[Theorems~3.8 and~3.21]{Gri}, and these increase with \(a\). The law of \(a\) has a density proportional to \(\mathcal Z(a)\prod_ve^{-\kappa(a_v^2-1)^2}\), where \(\mathcal Z(a)\) is the partition function of the Ising model with couplings \(\beta a_va_{v'}\). The derivative
\[
 \partial_{a_v}\log\mathcal Z(a)=\beta\sum_{v'\sim v}a_{v'}\ang{\sigma_v\sigma_{v'}}_a
\]
increases in every other amplitude by Griffiths' second inequality. So the density satisfies the lattice condition, and \(a\) has positive correlations. Combining the two facts gives (b). For (c) compare \(\Psi_\Lambda\) with the measure in which the edges of \(E(\Lambda)\setminus E(\Lambda')\) are removed. By the same inequality the ratio of the two densities of \(a\) is increasing in \(a\), and the parameters \(p_e\) increase from \(0\).
\end{proof}

For integers \(l,m\ge1\) let \(R(l,m)=\{-l,\dots,l\}\times\{-m,\dots,m\}\) and \(\Lambda_n=R(n,n)\). For real \(m\) we use \(\lfloor m\rfloor\). The following is \cite[Lemma~5.9]{GPPS25} for \(d=2\). It is the only result on the supercritical phase that we use.

\begin{theorem}[Gunaratnam, Panagiotis, Panis, Severo]\label{th:GPPS}
Let \(\beta>\beta_c(\kappa)\). There are \(\delta\in(0,1]\) and \(c_4>0\), depending on \(\beta\) and \(\kappa\), such that for all \(L\ge1\)
\[
 \Psi_{R(L,\delta L)}\big[\text{no open path in }R(L,\delta L/2)\text{ from its bottom to its top side}\big]\le e^{-c_4L} .
\]
\end{theorem}

In \cite{GPPS25} the single-site weight is \(\exp(-g\phi^4-a\phi^2)\) with \(g>0\) and any real \(a\). Our model is the case \(g=\kappa\), \(a=-2\kappa\), with the same \(\beta\) and the same definition of \(\beta_c\). Appendix~\ref{app:corr} contains the corrections with which we use the proof.

\subsection{Crossings in the long direction}

\begin{proposition}\label{pr:cross}
Let \(\beta>\beta_c(\kappa)\), let \(\delta,c_4\) be as in Theorem~\ref{th:GPPS}, and \(K_0=\lceil12/\delta\rceil+8\). For all \(n\ge1\),
\[
 \Psi_{\Lambda_{K_0n}}\big[\text{there is an open path in }R(2n,n)\text{ from its left to its right side}\big]\ge1-16n^2e^{-\frac23c_4n}.
\]
\end{proposition}
\begin{proof}
By symmetry we may consider bottom--top paths in \(\mathsf Q=R(n,2n)\). By planar duality there is no such open path if and only if there is a path of dual edges in \(\mathsf Q\), all crossing closed edges, from the line \(x=-n-\frac12\) to the line \(x=n+\frac12\), with heights strictly between \(-2n\) and \(2n\). Each endpoint has \(4n\) possible positions. So there are \(u\) on the left and \(v\) on the right line such that the event
\[
 \mathsf E=\{u\text{ and }v\text{ are joined by such a closed dual path in }\mathsf Q\}
\]
has probability \(\mathsf p:=\Psi_{\Lambda_{K_0n}}[\mathsf E]\) with
\[
 \Psi_{\Lambda_{K_0n}}[\text{no open bottom--top path in }\mathsf Q]\le16n^2\,\mathsf p .
\]
The reflection in the line \(x=n+\frac12\) is a symmetry of \(\Z^2\). It maps \(\mathsf E\) to an event in which \(v\) is joined to \(u+(4n+2)e_1\). Let
\[
 L=\Big\lceil\frac{4n+2}\delta\Big\rceil,\qquad N=\Big\lceil\frac{2L+1}{4n+2}\Big\rceil .
\]
Taking \(N\) translates by multiples of \((4n+2)e_1\) of this pair of events, and then a common horizontal translation, we get \(2N\) events \(\mathsf E_1,\dots,\mathsf E_{2N}\), images of \(\mathsf E\) under symmetries of \(\Z^2\). On their intersection a closed dual path joins the line \(x=-L-\frac12\) to a vertical line at or to the right of \(x=L+\frac12\), at heights less than \(2n\le\delta L/2-1\) in absolute value. So there is no open bottom--top path in \(R(L,\delta L/2)\).

Consider \(\Psi_{R(L,\delta L)}\), where edges outside \(R(L,\delta L)\) are closed. The centres of the images of \(\mathsf Q\) have distance at most \(L+3n+2\) from the origin, and
\[
 L+(L+3n+2)\le\frac{8n+4}\delta+3n+4\le\frac{12n}\delta+7n\le K_0n .
\]
So each image of \(\Lambda_{K_0n}\) contains \(R(L,\delta L)\). The events are decreasing, so closing the edges outside \(R(L,\delta L)\) only makes them more likely, and by Lemma~\ref{le:fk}(c) each has probability at least \(\mathsf p\) under \(\Psi_{R(L,\delta L)}\). By Lemma~\ref{le:fk}(b) and Theorem~\ref{th:GPPS},
\[
 \mathsf p^{2N}\le\Psi_{R(L,\delta L)}\Big[\bigcap_i\mathsf E_i\Big]\le e^{-c_4L} .
\]
Since \(\delta\le1\) gives \(L\ge4n+2\), we have \(N\le\frac{3L+1}{4n+2}\le\frac{3L}{4n}\). Hence \(\mathsf p\le e^{-c_4L/(2N)}\le e^{-\frac23c_4n}\).
\end{proof}

That these probabilities tend to one is proved in \cite[Section~6.1]{GPPS25}, with a general crossing theorem in place of the reflections used here. We need a rate. It depends on \(\beta\), and nothing is claimed uniformly as \(\beta\downarrow\beta_c(\kappa)\).

\subsection{Above the critical point}

\begin{proposition}\label{pr:above}
For every \(\beta>\beta_c(\kappa)\), \(\inf_{y,y'}\ang{\phi_y\phi_{y'}}_\HH>0\), where the infimum is over the sites of the wall.
\end{proposition}
\begin{proof}
Let \(K\ge K_0+1\) be even, \(s_0\ge1\) an integer to be chosen, and \(s_j=2^js_0\). For a wall site \(p=(p_1,1)\) and \(j\ge0\) consider the rectangles
\begin{align*}
 \mathsf V_i^j(p)&=[p_1-s_j,p_1+s_j]\times[Ks_j+2is_j,\ Ks_j+2is_j+4s_j],&&0\le i\le K/2,\\
 \mathsf H_i^j(p)&=[p_1-2s_j,p_1+2s_j]\times[Ks_j+2(i+1)s_j,\ Ks_j+2(i+2)s_j],&&-1\le i<K/2 .
\end{align*}
Let the good event at level \(j\) be that every \(\mathsf V_i^j\) contains an open path from bottom to top and every \(\mathsf H_i^j\) one from left to right. These are \(K+2\) crossings in the long direction. The rectangles are translates of \(R(s_j,2s_j)\) and \(R(2s_j,s_j)\). Their centres have height at least \((K+1)s_j>K_0s_j\), so by Proposition~\ref{pr:cross} and Lemma~\ref{le:fk}(c) each crossing has probability at least \(1-\epsilon_j\), \(\epsilon_j=16s_j^2e^{-\frac23c_4s_j}\), under \(\Psi_\Lambda\) for every finite \(\Lambda\subset\HH\) that contains the translate of \(\Lambda_{K_0s_j}\) around the centre.

The band of \(\mathsf H_i^j\) is the upper half of \(\mathsf V_i^j\) for \(i\ge0\), and the lower half of \(\mathsf V_{i+1}^j\) for \(i\le K/2-1\). A horizontal crossing of \(\mathsf H_i^j\) meets every vertical crossing of this band inside \([p_1-s_j,p_1+s_j]\). So at a good level all the paths are connected with each other. The last rectangle \(\mathsf V^j_{K/2}\) has heights from \(2Ks_j=Ks_{j+1}\) to \(2Ks_j+4s_j=Ks_{j+1}+2s_{j+1}\), and this is the band of \(\mathsf H_{-1}^{j+1}\), the lowest horizontal rectangle of the next level. So the paths of neighbouring good levels are connected as well.

Let \(y,y'\) be wall sites at distance \(n\), and let \(J\) be the smallest index with \(s_J\ge n\). Suppose that the levels \(0,\dots,J\) are good for \(p=y\) and for \(p=y'\). A horizontal crossing of \(\mathsf H_{-1}^J(y)\) meets the vertical crossing of \(\mathsf V_0^J(y')\), because \([y_1'-s_J,y_1'+s_J]\subset[y_1-2s_J,y_1+2s_J]\). Suppose in addition that for \(p=y,y'\) all edges in \([p_1-s_0,p_1+s_0]\times[1,(K+4)s_0]\) are open and \(a_p\ge\frac12\). This block contains \(p\) and \(\mathsf V_0^0(p)\). Then \(y\leftrightarrow y'\).

All these events are increasing. For each \(p\), the last one has probability at least some \(\mathsf p_0(s_0)>0\), uniformly in \(\Lambda\) containing the block, by Lemma~\ref{le:fk}(c). By Lemma~\ref{le:fk}(a),(b), for \(\Lambda\) large,
\[
 \ang{\phi_y\phi_{y'}}_\HH\ge\ang{\phi_y\phi_{y'}}_\Lambda\ge\tfrac14\Psi_\Lambda\big[y\leftrightarrow y',\,a_y,a_{y'}\ge\tfrac12\big]\ge\tfrac14\,\mathsf p_0(s_0)^2\prod_{j\ge0}(1-\epsilon_j)^{2(K+2)} .
\]
Choose \(s_0\) so large that \(\sum_j\epsilon_j\le\frac12\). Then the product is positive, and the right side does not depend on \(y,y'\).
\end{proof}

If \(\beta_*>\beta_c(\kappa)\), then Proposition~\ref{pr:above} contradicts the upper bound in \eqref{eq:onen}. We have shown \(\beta_*=\beta_c(\kappa)\).

\subsection{Proof of the main results}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Given \(\theta\), take \(\Gamma=\Gamma(\theta)\), \(\kappa_0(\theta)\) large and \(\mathbf x(\kappa)\) as in Proposition~\ref{pr:tune}, and \(t=f(z)\). Since \(\beta_*=\beta_c(\kappa)\), \eqref{eq:params} gives the bounds on \(\beta_c(\kappa)\) and \(z\), and Corollary~\ref{co:limitpf} the bound on \(Z_\sigma\). By Proposition~\ref{pr:free}, \(G_*(A)=G(A)\), so \eqref{eq:main} is the estimate of Corollary~\ref{co:limitpf}. The statement on cylinders is Proposition~\ref{pr:limit}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:four}]
The distances are \(|s_i-s_j|R+O(1)\). The case \(m=2\) of \eqref{eq:main} and \eqref{eq:Iasym} give the first claim. Write \(I_{ij}=I_z(|x_i-x_j|)\) and \(G_{ij}=Z_\sigma^2I_{ij}+R_{ij}\) with \(|R_{ij}|\le C\kappa^{-1}R^{-1-\theta}\). The cases \(m=4\) and \(m=2\) of \eqref{eq:main} give
\[
 \big|G(\{y_1,\dots,y_4\})-G_{12}G_{34}+G_{13}G_{24}-G_{14}G_{23}\big|\le C_{s,\theta}\,\kappa^{-1}R^{-2-\theta},
\]
since the terms \(Z_\sigma^4I_{ij}I_{kl}\) cancel. The denominator \(G_{13}G_{24}\) is at least \(c_sR^{-2}\) for large \(R\).
\end{proof}

\appendix
\section{Corrections used in the proof of Theorem~\ref{th:GPPS}}\label{app:corr}

Theorem~\ref{th:GPPS} is Lemma~5.9 of \cite{GPPS25} for \(d=2\). The approach there is robust, and the steps on which this lemma depends hold after the changes below. We give them with proofs, for \(d=2\). Of the numbered statements discussed below, only the first part of Proposition~2.2 and the constant in Proposition~5.5 of \cite{GPPS25} are changed. The other lemmas and propositions, Lemma~5.9 included, hold for \(d=2\) as printed. The numbering of \cite{GPPS25} is that of version~2 on arXiv, and we use its notation: \(\ang\cdot_{\Lambda,\beta,\mathsf h}\) is the \(\phi^4\) measure on \(\Lambda\) with the additional weight \(\exp(\beta\sum_x\mathsf h_x\phi_x)\), \(R(L,m)\) is the rectangle of Section~\ref{sec:crit} and \(\Lambda_L^+=\Lambda_L(Le_2)\) is the box of side \(2L\) that rests on the wall \(x_2=0\). By the \emph{tail bounds} we mean \cite[Proposition~2.6]{GPPS25}, which follows from \cite[Appendix~D]{GPPS22}. They bound all moments of \(\phi_x\), and all exponential moments of \(\phi_x^2\), uniformly in the domain when the fields are bounded, and also at a large distance from the sites with larger fields.

We make no statement about the parts of \cite{GPPS25} that are not used here, in particular dimensions \(d\ge3\), large deviations and dynamics.

\subsection{Monotonicity in the couplings}\label{app:mono}

Proposition~2.2 of \cite{GPPS25} states two monotonicity properties in the couplings \(J\) and the fields \(\mathsf h\): one for increasing functions of the field \(\phi\) and one for increasing functions of \((|\phi_x|)\). The second one is correct. It follows from the FKG inequality for \((|\phi_x|)\): the law of this field has density proportional to \(\mathcal Z_{J,\mathsf h}(a)\) with respect to a product measure, where \(\mathcal Z_{J,\mathsf h}(a)\) is an Ising partition function, and \(\partial_{a_x}\log(\mathcal Z_{J_2,\mathsf h_2}/\mathcal Z_{J_1,\mathsf h_1})\ge0\) for \(J_1\le J_2\), \(|\mathsf h_1|\le\mathsf h_2\) by Ginibre's inequality. The first one is correct if \(J_1=J_2\), by the FKG inequality. It fails in general if the couplings differ. Take two sites without field and \(F=\1\{\max(\phi_1,\phi_2)>0\}\). By symmetry
\[
 \ang F=1-\tfrac14\big(1+\ang{\sgn\phi_1\sgn\phi_2}\big),
\]
which is \(\frac34\) for \(J=0\) and smaller for \(J>0\).

The property is applied to increasing volumes, where couplings are added, at the following places. In each case a weaker argument suffices.

\emph{Weak limits in Remark~3.2.} Let \(\mu\) be a weak limit of the measures on \(\Lambda_L\) with field \(\mathsf h_L\), and let \(\Delta\) be a fixed box. Condition on the spins outside \(\Delta\). By the tail bounds the spins next to \(\Delta\) are at most \(\mathfrak M_\Delta\) with probability \(1-o(1)\) as \(\Delta\uparrow\Z^2\), and then monotonicity in the field alone gives \(\ang F_\mu\le\ang F_{\Delta,\mathfrak p_\Delta}+o(1)\) for bounded increasing local \(F\). The right side tends to \(\ang F^+\). So \(\mu\) is dominated by the plus state, which is what the remark needs.

\emph{Lemma~3.4, the measures \(\ang\cdot^{0,h}_{\Lambda_L^+}\), and Lemma~5.4, the measures \(\ang\cdot^{+,+}_{R(L,M)}\) as \(M\to\infty\).} When the volume grows, couplings and nonnegative fields are added. By Griffiths' inequalities every moment \(\ang{\prod_x\phi_x^{A_x}}\) increases, and by the tail bounds it stays bounded. So all moments converge. The measures are tight and have uniformly bounded exponential moments of all orders. Every weak limit is therefore determined by its moments, and the measures converge weakly. For \(\ang\cdot^{+,-}_{R(L,M)}\) the argument of \cite{GPPS25} applies: flipping the signs in the lower half gives a density proportional to \(\exp(-2\beta\sum_x\phi_{(x,0)}\phi_{(x,1)})\) with respect to \(\ang\cdot^{+,+}_{R(L,M)}\), a function of finitely many spins which is uniformly integrable by the tail bounds.

\emph{Lemma~5.6.} Only means \(\ang{\phi_x}\) with nonnegative fields are compared there, and Griffiths' inequalities suffice.

\subsection{Merging of clusters}\label{app:merge}

The proof of Lemma~3.7 of \cite{GPPS25} uses that all points of a block are joined with positive probability. This comes from the lemma ``Cluster merging at finite cost'' of \cite[Section~4]{GPPS22}. We state it and complete one step of its proof. The lemma holds as stated there, so its applications in \cite{GPPS22} are not affected. The positivity is also obtained in a different way from the limit theorem of Krachun, Panagiotis and Panis \cite{KPP}, as it is quoted in \cite[Appendix~A.2]{GPPS25}.

Let \(K_N\) be the complete graph on \(N\) vertices with the coupling \(d_N=\frac1N(1-\frac{2a}{\sqrt{12gN}})\) of the Griffiths--Simon approximation, and let \(\mathsf S\) be a set of \(2k\) vertices. Let \(\mathsf n_1,\mathsf n_2\) be independent random currents on \(K_N\), the first one with sources \(\mathsf S\) and the second one without sources, and let \(\mathbb P_N\) be their law. The clusters of \(\mathsf n_1+\mathsf n_2\) induce a partition \(\mathscr P\) of \(\mathsf S\) into sets of even size. For a partition \(P=\{P_1,P_2,\dots\}\) let \(P^{i,j}\) be the partition in which \(P_i\) and \(P_j\) are merged.

\begin{lemma}\label{le:merge}
For every \(\varepsilon\in(0,1)\) there are \(\delta'>0\) and \(N_0\), depending on \(\varepsilon,k,g,a\), such that for \(N\ge N_0\) and all \(i\ne j\): if \(\mathbb P_N[\mathscr P=P]\ge\varepsilon\), then \(\mathbb P_N[\mathscr P=P^{i,j}]\ge\delta'\,\mathbb P_N[\mathscr P=P]\).
\end{lemma}
\begin{proof}
On \(\{\mathscr P=P\}\) let \(\mathscr C_r\) be the cluster containing \(P_r\), and \(\pi_r\subset\mathscr C_r\) the set of vertices on self-avoiding open paths between two distinct points of \(P_r\). It is shown in \cite{GPPS22} that for some \(c=c(\varepsilon)>0\) and large \(N\)
\begin{equation}\label{eq:size}
 \mathbb P_N\big[\mathscr P=P,\ |\pi_i|\ge c\sqrt N,\ |\pi_j|\ge c\sqrt N\big]\ge\tfrac12\,\mathbb P_N[\mathscr P=P] .
\end{equation}
For \(x\in\pi_i\setminus\mathsf S\), \(y\in\pi_j\setminus\mathsf S\) glue \(y\) to \(x\), call the resulting vertex \(x\), and let \(y\) become an isolated vertex. The new pair of currents has the same probability, since \(x\) and \(y\) are in different clusters and have no common open neighbour, and it belongs to \(\{\mathscr P=P^{i,j}\}\).

\emph{The fibres.} Consider a glued pair. The vertex \(x\) is determined by it: it is the only vertex outside \(\mathsf S\) whose removal separates \(P_i\) from \(P_j\). In fact any other such vertex would have to separate \(x\) from \(P_i\) in \(\mathscr C_i\) or from \(P_j\) in \(\mathscr C_j\), which is impossible because \(x\in\pi_i\) and \(y\in\pi_j\). Consider the components of the cluster of \(x\) after the removal of \(x\). A component containing a point of \(P_i\) or \(P_j\) was attached to \(x\) or to \(y\), respectively. But a component without sources may have been attached to either. Let \(\mathsf D(x)\) and \(\mathsf D(y)\) be the numbers of components without sources that arise when \(x\) is removed from \(\mathscr C_i\) and \(y\) from \(\mathscr C_j\). The number \(\mathsf D(x)+\mathsf D(y)\) is a function of the glued pair, and at most \(N2^{\mathsf D(x)+\mathsf D(y)}\) choices of \((\mathsf n_1,\mathsf n_2,x,y)\) lead to the same glued pair, the factor \(N\) being for the label \(y\). (In \cite{GPPS22} the factor \(2^{\mathsf D(x)+\mathsf D(y)}\) is missing.) We therefore give the choice \((x,y)\) the weight \(2^{-\mathsf D(x)-\mathsf D(y)}\). The total weight of the choices that lead to a given glued pair is at most \(N\).

\emph{The total weight of the choices.} Let \(|\mathsf n|\) be the sum of the values of \(\mathsf n_1+\mathsf n_2\) over all edges. We have
\[
 \mathbb E_N|\mathsf n|=\sum_ed_N\Big(\frac{\ang{\sigma_{\mathsf S}\sigma_e}_{K_N}}{\ang{\sigma_{\mathsf S}}_{K_N}}+\ang{\sigma_e}_{K_N}\Big)\le C\sqrt N ,
\]
where \(\sigma_e\) is the product of the two spins of \(e\). Indeed, the correlation of \(j\) distinct spins on \(K_N\) is of order \(N^{-j/4}\). So the ratio is \(O(N^{-1/2})\) for the at most \(N^2\) edges disjoint from \(\mathsf S\), it is \(1\) for the at most \(2kN\) edges with one end in \(\mathsf S\), and \(O(N^{1/2})\) for the at most \(2k^2\) edges inside \(\mathsf S\). By Markov's inequality \(|\mathsf n|>K\sqrt N\) has probability at most \(\varepsilon/4\le\frac14\mathbb P_N[\mathscr P=P]\) for \(K=4C/\varepsilon\). So the event in \eqref{eq:size} together with \(|\mathsf n|\le K\sqrt N\) has probability at least \(\frac14\mathbb P_N[\mathscr P=P]\). On this event \(\sum_{x}\mathsf D(x)\le2|\mathsf n|\le2K\sqrt N\), since \(\mathsf D(x)\) is at most the degree of \(x\). The set \(\pi_i\setminus\mathsf S\) has at least \(\frac c2\sqrt N\) points for large \(N\), so the average of \(\mathsf D\) over it is at most \(4K/c\). By Jensen's inequality \(\sum_{x\in\pi_i\setminus\mathsf S}2^{-\mathsf D(x)}\ge\frac c2\sqrt N\,2^{-4K/c}\), and the same holds for \(\pi_j\). The total weight of the choices is at least \(c'N\) with \(c'=\frac{c^2}4\,2^{-8K/c}\).

\emph{Conclusion.} Summing over the pairs in this event and over the weighted choices,
\[
 \tfrac14\,\mathbb P_N[\mathscr P=P]\,c'N\le N\,\mathbb P_N[\mathscr P=P^{i,j}] ,
\]
and the claim holds with \(\delta'=c'/4\).
\end{proof}

\subsection{Infinite clusters at the wall}\label{app:touch}

In the proof of Lemma~3.7 of \cite{GPPS25} the number \(\mathcal T_L\) of coarse trifurcations is bounded by the number \(\mathcal N_L\) of infinite clusters that meet \(\Lambda_L^+\). One infinite cluster can contain many trifurcations, so this does not hold in general. The proof of \cite[Proposition~5.13]{GPPS22}, to which \cite{GPPS25} refers at this point, bounds the number of trifurcations by the number of edges that leave the box. This gives \(\mathbf E[\mathcal T_L]\le CL\), which is all that is used. We include a proof for the half-plane.

Recall the setting: \(\mathcal H_1\) is the graph of a single tangled current \(\mathbf n_1\) in the half-plane \(\mathbb H_0=\Z\times\{0,1,\dots\}\), without the ghost. We use \(m\)-boxes at mutual distance at least \(m\). An \(m\)-box is a coarse trifurcation if \(\mathbf n_1\ge1\) on all its edges and all points of each of its blocks are tangled together, so that its points form a connected set \(\mathsf B\), and if removing \(\mathsf B\) leaves at least three infinite components of its cluster. These are the boxes produced by the insertion tolerance argument in \cite{GPPS25}.

\begin{lemma}
\(\mathcal T_L\) is at most the sum of \(\mathbf n_1(xy)\) over the edges \(xy\) of \(\mathbb H_0\) with \(x\in\Lambda_L^+\), \(y\notin\Lambda_L^+\). Consequently \(\mathbf E[\mathcal T_L]\le CL\).
\end{lemma}
\begin{proof}
Let \(\mathsf B_1,\dots,\mathsf B_k\) be the trifurcations counted in \(\mathcal T_L\) that belong to one infinite cluster \(\mathscr C\). We show by induction on \(k\ge1\), for any infinite connected locally finite graph \(\mathscr C\) and disjoint finite connected sets \(\mathsf B_i\) with this property, that \(\mathscr C\setminus\bigcup_i\mathsf B_i\) has at least \(k+2\) infinite components. The case \(k=1\) is the definition. For \(k\ge2\) let \(\mathscr K_1,\dots,\mathscr K_r\), \(r\ge3\), be the infinite components of \(\mathscr C\setminus\mathsf B_k\). If \(\mathsf B_j\), \(j<k\), were in a finite component, then \(\mathscr C\setminus\mathsf B_j\) would have only one infinite component. So each \(\mathsf B_j\) is in some \(\mathscr K_s\). Let \(k_s\) be the number of those in \(\mathscr K_s\), so \(\sum_sk_s=k-1\). Attach an infinite ray to \(\mathsf B_k\) and consider the graph \(\mathscr K_s^+\) formed by \(\mathscr K_s\), \(\mathsf B_k\) and the ray. Each of the \(k_s\) sets in \(\mathscr K_s\) is a trifurcation of \(\mathscr K_s^+\), because the infinite components of \(\mathscr C\setminus\mathsf B_j\) which do not contain \(\mathsf B_k\) are in \(\mathscr K_s\). If \(k_s\ge1\), the induction hypothesis gives at least \(k_s+2\) infinite components of \(\mathscr K_s^+\) after the removal of these sets, and at most one of them contains \(\mathsf B_k\). So at least \(k_s+1\) infinite components are contained in \(\mathscr K_s\), and this is true also for \(k_s=0\). The sum over \(s\) is at least \(k-1+r\ge k+2\).

Each of these infinite components has a point in \(\Lambda_L^+\), next to some \(\mathsf B_i\), and it is infinite. So it contains an edge of \(\mathcal H_1\) that leaves \(\Lambda_L^+\). Different components, and different clusters, have different edges. The number of edges of \(\mathcal H_1\) over \(xy\) is \(\mathbf n_1(xy)\), which proves the first claim. There are at most \(CL\) edges \(xy\) of this kind, and \(\mathbf E[\mathbf n_1(xy)]\le C\) by \cite[Lemma~A.1]{GPPS25} and the tail bounds.
\end{proof}

With this bound the proof continues as in \cite{GPPS25}, with two adjustments. The boxes counted in \(\mathcal T_L\) should be centred on a translate \(8m\mathbb H_0+je_2\), \(0\le j<8m\), chosen such that the heights \(j+8m\mathbb N\) contain at least the fraction \(1/(8m)\) of \(\mathcal K\cap[0,L-8m]\), where \(\mathcal K\) is the set of heights that is shown to be finite there. And the covering of \(\partial\Lambda_L^+\) needs \(\lceil2L/m\rceil\) layers.

\subsection{Positivity of the surface tension}

For \(d=2\) the proof of Proposition~5.5 of \cite{GPPS25} gives the bound with the constant \(\frac14\) in place of \(\frac12\). We do not claim that the printed bound is false, and only the positivity is used. It implies Lemma~5.7 there. For \(d=2\) it reads as follows. Let \(\mathsf h^{+,+}\) be the field equal to \(1\) at the sites with \(|x_1|\ge L-\log L\) of the strip \(\{-L,\dots,L\}\times\Z\) and \(0\) elsewhere. The sites with a field are joined to a ghost vertex \(\mathfrak g^+\) if \(x_2\ge1\), and to \(\mathfrak g^-\) if \(x_2\le0\). In the weight \(2^{k(\omega)}\) the two ghosts are identified. Then for \(\beta>\beta_c\) there is \(c_2>0\) such that the free random cluster measure on the strip satisfies
\begin{equation}\label{eq:strip}
 \Psi^0_{\mathsf h^{+,+}}\big[\mathfrak g^-\not\leftrightarrow\mathfrak g^+\big]\le e^{-c_2L},\qquad L\ge1 .
\end{equation}

\subsection{From the strip to a rectangle}

Let \(\Psi^{0,s}_{R(L,m)}\) be the free random cluster measure on \(R(L,m)\) with the field \(s\) on the top and bottom rows and no other field. The next lemma is \cite[Lemma~5.8]{GPPS25} for \(d=2\). There \(\delta\) is chosen last, depending on a constant \(M\), while the bound used for the event \(\mathcal B\) there requires \(M\) to grow as \(\delta\to0\). This can be repaired within that argument, since it suffices that \(\mathcal B\) fails with probability at most \(e^{-|E(T)|}\), and this holds with \(M\) independent of \(\delta\). Also the layer \(T\) has to be moved inwards by one column, because the columns \(|x_1|=L-\log L\) carry a field. The following variant of the second step avoids these points.

\begin{lemma}\label{le:rect}
Let \(\beta>\beta_c\). There are \(H\ge1\), \(\delta\in(0,1]\) and \(c_3>0\) such that for all \(L\ge1\)
\[
 \Psi^{0,H}_{R(L,\delta L)}\big[\text{no open path from the bottom to the top row}\big]\le e^{-c_3L}.
\]
\end{lemma}
\begin{proof}
\emph{Step 1, as in \cite{GPPS25}.} Let \(m\ge1\) and let \(\mathsf A\) consist of the two rows \(x_2=\pm(m+1)\) of the strip. By the FKG inequality and the tail bounds there is \(H\), independent of \(m\) and \(L\), such that \(\Psi^0_{\mathsf h^{+,+}}[a\le H\text{ on }\mathsf A]\ge e^{-c_2L/2}\). By monotonicity the event \(\{\mathfrak g^-\not\leftrightarrow\mathfrak g^+\}\) becomes less likely if we condition on \(a=H\) on \(\mathsf A\) instead of \(a\le H\), and by FKG still less likely if we also condition on the event that all edges inside \(\mathsf A\) are open and that its upper row is joined to \(\mathfrak g^+\) and its lower row to \(\mathfrak g^-\) by open edges. By the domain Markov property the conditional measure in \(R=R(L,m)\) is then the free measure \(\Psi\) with the field \(\mathsf h=\mathsf h^{+,+}+H\1_{\{|x_2|=m\}}\), where the field \(H\) of the top row is attached to \(\mathfrak g^+\) and that of the bottom row to \(\mathfrak g^-\). So \eqref{eq:strip} implies
\begin{equation}\label{eq:box}
 \Psi\big[\mathfrak g^-\not\leftrightarrow\mathfrak g^+\big]\le e^{-c_2L/2}.
\end{equation}

\emph{Step 2.} Let \(L'\) be the largest integer smaller than \(L-\log L\). Let \(\mathsf T\) be the set of the edges between the columns \(x_1=\pm L'\) and \(x_1=\pm(L'+1)\) and of the edges between the rows \(x_2=0\) and \(x_2=1\) in the columns \(L'<|x_1|\le L\). It has at most \(4m+2\log L+4\) elements. Let \(\mathscr E\) be the event that \(R'=R(L',m)\) contains no open path from its bottom to its top row. If all edges of \(\mathsf T\) are closed and \(\mathscr E\) occurs, then \(\mathfrak g^-\not\leftrightarrow\mathfrak g^+\). In fact, \(R'\) is then separated from the rest of \(R\), the upper and the lower parts of the columns \(L'<|x_1|\le L\) are separated from each other and are joined only to \(\mathfrak g^+\) and only to \(\mathfrak g^-\), respectively, and in \(R'\) only the top row is joined to \(\mathfrak g^+\) and only the bottom row to \(\mathfrak g^-\).

Let \(\Psi_{\mathsf T}\) be the measure \(\Psi\) with the edges of \(\mathsf T\) deleted, let \(Z\), \(Z_{\mathsf T}\) be the two partition functions, and \(\mathsf s=\sum_{xy\in\mathsf T}a_xa_y\). A closed edge \(xy\) has the weight \(e^{\beta a_xa_y}(1-p_{xy})=e^{-\beta a_xa_y}\). Therefore
\[
 \Psi\big[\{\omega=0\text{ on }\mathsf T\}\cap\mathscr E\big]=\frac{Z_{\mathsf T}}Z\,\Psi_{\mathsf T}\big[e^{-\beta\mathsf s}\1_{\mathscr E}\big]\ge\frac{Z_{\mathsf T}}Z\,\Psi_{\mathsf T}\big[e^{-\beta\mathsf s}\big]\,\Psi_{\mathsf T}[\mathscr E] ,
\]
by the FKG inequality for the two decreasing functions \(e^{-\beta\mathsf s}\) and \(\1_{\mathscr E}\). By Jensen's inequality and the tail bounds, with a constant \(C_H\) that depends on \(\beta,\kappa,H\) only,
\[
 \Psi_{\mathsf T}\big[e^{-\beta\mathsf s}\big]\ge e^{-\beta\Psi_{\mathsf T}[\mathsf s]}\ge e^{-C_H|\mathsf T|},\qquad
 \frac{Z_{\mathsf T}}Z=\Big\langle e^{-\beta\sum_{xy\in\mathsf T}\phi_x\phi_y}\Big\rangle_{R,\mathsf h}\ge e^{-\beta\sum_{xy\in\mathsf T}\ang{\phi_x\phi_y}_{R,\mathsf h}}\ge e^{-C_H|\mathsf T|} .
\]
Finally \(\Psi_{\mathsf T}[\mathscr E]=\Psi^{0,H}_{R'}[\mathscr E]\), since without \(\mathsf T\) the rectangle \(R'\) is connected to the rest only through the ghosts. With \eqref{eq:box} we obtain
\begin{equation}\label{eq:rect}
 \Psi^{0,H}_{R(L',m)}[\mathscr E]\le\exp\big(2C_H(4m+2\log L+4)-\tfrac{c_2}2L\big).
\end{equation}
Choose \(\delta\in(0,1]\) with \(8C_H\delta\le c_2/8\) and take \(m=\lfloor\delta L'\rfloor\). If \(m\ge1\) and \(L\) is large, the right side of \eqref{eq:rect} is at most \(e^{-c_2L/4}\). As \(L\) increases by one, \(L-\log L\) increases by less than one, so \(L'\) takes all sufficiently large integer values. This proves the claim for large \(L'\) in place of \(L\). For the remaining values we decrease \(c_3\). If \(\delta L'<1\), the rectangle is a single row and the event is empty.
\end{proof}

\subsection{From a field on the wall to free boundary conditions}

We now prove Theorem~\ref{th:GPPS}, following \cite{GPPS25}. In the formula for the derivative in the field printed there, a sign is wrong. As a result the function \(G_x\) appears as decreasing, whereas it is increasing. With the correct sign the argument goes through with the inequalities reversed. The parameter \(\epsilon\), which is chosen small at the end, has to be less than \(\delta/4\).

Let \(H,\delta,c_3\) be as in Lemma~\ref{le:rect}. Write \(\Psi^s=\Psi^{0,s}_{R(L,\delta L)}\), \(0\le s\le H\), and let \(\mathscr D\) be the event that \(R(L,\delta L/2)\) contains no open path from its bottom to its top row. A path between the bottom and top rows of \(R(L,\delta L)\) contains one of \(R(L,\delta L/2)\). So \(\Psi^H[\mathscr D]\le e^{-c_3L}\).

\emph{The derivative.} Let \(\mathsf W\) be the set of the \(2(2L+1)\) sites in the top and bottom rows of \(R(L,\delta L)\). For \(x\in\mathsf W\) the edge between \(x\) and the ghost \(\mathfrak g\) has the weight \(e^{\beta sa_x}p^{\omega}(1-p)^{1-\omega}\) with \(p=1-e^{-2\beta sa_x}\), \(\omega=\omega_{x\mathfrak g}\). The derivative of its logarithm in \(s\) is
\[
 F_x=-\beta a_x+\frac{2\beta a_x\,\omega_{x\mathfrak g}}{p}.
\]
Given all other variables, \(\omega_{x\mathfrak g}=1\) has probability \(p\) if \(x\) is joined to \(\mathfrak g\) without this edge, and \(p/(2-p)\) otherwise. In the first case the conditional mean of \(F_x\) is \(\beta a_x\). In the second case it is \(\beta a_x\,p/(2-p)\). So in both cases it is the conditional mean of
\[
 G_x=\beta a_x\1\{x\leftrightarrow\mathfrak g\}\ge0 ,
\]
which is an increasing function. The event \(\mathscr D\) does not depend on \(\omega_{x\mathfrak g}\). So for \(0<s\le H\)
\begin{equation}\label{eq:dlog}
 \partial_s\log\Psi^s[\mathscr D]=\sum_{x\in\mathsf W}\big(\Psi^s[G_x\,|\,\mathscr D]-\Psi^s[G_x]\big)\le0 ,
\end{equation}
where the inequality holds by FKG because \(\mathscr D\) is decreasing. We need a lower bound for the terms. By the analogue of Lemma~\ref{le:fk}(a) with a field, \(\Psi^s[G_x]=\beta\ang{\phi_x}^s\), where \(\ang\cdot^s\) is the \(\phi^4\) measure on \(R(L,\delta L)\) with field \(s\) on \(\mathsf W\). By the tail bounds it is at most a constant \(C\), for all \(x\in\mathsf W\) and \(s\le H\).

\emph{Sites away from the corners.} Let \(0<\epsilon<\delta/4\) and \(n=\lfloor\epsilon L\rfloor\). Let \(x\) be in the bottom row with \(|x_1|\le L-n\), and let \(\mathsf B_x\) be the translate of \(\Lambda_n^+\) whose bottom row is centred at \(x\). Its height is \(2n\). Since \(2\epsilon<\delta/2\), for large \(L\) the box \(\mathsf B_x\) does not meet \(R(L,\delta L/2)\). So \(\mathscr D\) is determined by the variables outside \(\mathsf B_x\). Given these variables, the law in \(\mathsf B_x\) dominates the free measure on \(\mathsf B_x\) with the field \(s\) on the bottom row. Therefore
\[
 \Psi^s[G_x\,|\,\mathscr D]\ge\beta\ang{\phi_0}^{0,s}_{\Lambda_n^+} .
\]
On the other hand, condition in \(\ang{\phi_x}^s\) on the spins outside \(\mathsf B_x\). By the tail bounds those next to \(\mathsf B_x\) are at most \(\mathfrak M_{\mathsf B_x}\) with probability \(1-o(1)\), and \(\ang{\phi_x^2}^s\le C\). By monotonicity in the field and the Cauchy--Schwarz inequality,
\[
 \Psi^s[G_x]=\beta\ang{\phi_x}^s\le\beta\ang{\phi_0}^{\mathfrak p,s}_{\Lambda_n^+}+o(1),
\]
uniformly in \(x\) and \(s\in[0,H]\), where \(\mathfrak p\) is the corresponding field on the three other sides of the box. By \cite[Lemma~3.4 and Proposition~3.6]{GPPS25}, for each \(s>0\)
\[
 \lim_{n\to\infty}\ang{\phi_0}^{\mathfrak p,s}_{\Lambda_n^+}=\ang{\phi_0}^{+,s}_{\mathbb H_0}=\ang{\phi_0}^{0,s}_{\mathbb H_0}=\lim_{n\to\infty}\ang{\phi_0}^{0,s}_{\Lambda_n^+}.
\]
So \(0\le\Psi^s[G_x]-\Psi^s[G_x|\mathscr D]\le\mathsf r_L(s)\) with \(\mathsf r_L\le C\) and \(\mathsf r_L(s)\to0\) for each \(s\in(0,H]\). The top row is treated in the same way.

\emph{Conclusion.} At most \(4\epsilon L\) sites of \(\mathsf W\) are not covered, and for them we use \(0\le\Psi^s[G_x]-\Psi^s[G_x|\mathscr D]\le C\). We integrate \eqref{eq:dlog} over \((0,H]\). Since \(\Psi^s[\mathscr D]\) is continuous at \(s=0\),
\[
 \log\Psi^0[\mathscr D]\le\log\Psi^H[\mathscr D]+4C\epsilon HL+2(2L+1)\int_0^H\mathsf r_L(s)\dd s .
\]
The integral tends to \(0\) by dominated convergence. Choose \(\epsilon<\delta/4\) with \(4C\epsilon H\le c_3/4\). Then \(\log\Psi^0[\mathscr D]\le-\frac{c_3}2L\) for all large \(L\). For the remaining \(L\) we have \(\Psi^0[\mathscr D]<1\), and we decrease the constant. This proves Theorem~\ref{th:GPPS}.\qed

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of the identities, examine the parts of the proof of Lemma~5.9 in \cite{GPPS25} that are used here, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}